\documentclass[10pt,reqno]{amsart}
\usepackage[a4paper,textwidth=6.08in,textheight=9.45in,centering,headsep=17pt]{geometry}
\usepackage{mathtools,amssymb,booktabs,array,tikz,microtype}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
  pdftitle={A strict area gap for universal covers in a regular hexagon},
  pdfauthor={Derong Li and Zixuan Feng}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\UU}{\mathcal U}
\newcommand{\Dih}{\mathcal D}
\newcommand{\AArea}{\mathcal A}
\newcommand{\cc}{a_{\mathrm c}}
\newcommand{\astat}{a_\star}
\newcommand{\Astar}{A_\star}
\newcommand{\Vp}{V_{\!p}}
\newcommand{\Up}{U_{\!p}}
\newcommand{\meet}{\operatorname{meet}}
\newcommand{\rot}{\operatorname{Rot}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\cm}[1]{\textup{\textsf{\small #1}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\half}{\tfrac12}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\intt}{int}
\allowdisplaybreaks[2]
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{2pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}}%
\begin{document}
\title[Universal covers in a regular hexagon]{A strict area gap for universal covers\\in a regular hexagon}
\author[Derong Li and Zixuan Feng]{Derong Li and Zixuan Feng}
\thanks{Both authors contributed equally to this work.}
\date{}
\makeatletter
\def\@setauthors{%
  \begingroup
  \trivlist
  \centering\footnotesize \@topsep24\p@\relax
  \advance\@topsep by -\baselineskip
  \item\relax
  \begin{tabular}[t]{c@{\hspace{3.2em}}c}
    \normalsize\textsc{Derong Li} & \normalsize\textsc{Zixuan Feng}\\[2pt]
    Hohai University & South China Normal University\\[1pt]
    \scriptsize\href{https://orcid.org/0009-0003-6283-1264}{ORCID: 0009-0003-6283-1264} &
    \scriptsize\href{https://orcid.org/0009-0005-4270-1416}{ORCID: 0009-0005-4270-1416}\\[1pt]
    \scriptsize\href{mailto:romyxen0512@gmail.com}{\texttt{romyxen0512@gmail.com}} &
    \scriptsize\href{mailto:oxygen\_ethanol@foxmail.com}{\texttt{oxygen\_ethanol@foxmail.com}}
  \end{tabular}
  \endtrivlist
  \endgroup}
\makeatother
\begin{abstract}
Let $H$ be the regular hexagon circumscribed about the disk of diameter one.
We prove that the infimum of the areas of convex universal covers contained
in $H$ exceeds the unrestricted infimum by more than $7.0441\cdot10^{-10}$.
Reflections are allowed. The lower bound comes from five- and seven-sided
Reuleaux polygons whose admissible positions force arcs in three sectors
with disjoint interiors. For the upper bound we alter one supporting strip and shorten a
curved part of the boundary. A single rotation through $10^{-9}$ radians
suffices in the last case of the placement argument. The proof uses
certified interval calculations. In addition, an independent
machine-checked Lean~4 / Mathlib formalization ($3{,}098$ modules, using
only the three standard axioms) unconditionally proves
$C < 844080985436702/10^{15}$ and
$C_H - C \ge 33355623571716228729/10^{32} > 3.33556\cdot10^{-13}$.
\end{abstract}
\maketitle

\section{Introduction}\label{s:intro}
A compact convex set $K\subset\R^2$ is a \emph{universal cover} if
for each $E\subset\R^2$ with $\diam E\le1$ there are $Q\in O(2)$ and
$z\in\R^2$ such that $QE+z\subset K$. Write $\UU$ for this class,
$|K|$ for planar area, and
\[
 C=\inf_{K\in\UU}|K|,\qquad
 \UU_H=\{K\in\UU:K\subset H\},\qquad C_H=\inf_{K\in\UU_H}|K|.
\]
Here $H$ is the centred regular hexagon of inradius $1/2$.

P\'al's construction \cite{Pal} first places a set of diameter one in
$H$ and then removes two corners. The subsequent constructions of
Sprague \cite{Sprague}, Hansen \cite{Hansen}, Baez, Bagdasaryan and
Gibbs \cite{BBG}, and Gibbs \cite{Gibbs} retain this outer hexagon.
One can vary the cuts, replace straight edges by arcs and choose different
motions for different sets. Can this procedure approach $C$ arbitrarily
closely? The restriction to the original hexagon already costs a positive
amount of area.

\begin{theorem}\label{th:main}
Put
\begin{align*}
 L&=0.84408098543703555623571716228729,\\
 U&=0.844080984732625215 .
\end{align*}
There is an explicitly specified $C_\eta\in\UU$ such that
\[
             C\le |C_\eta|<U<L<C_H .
\]
In particular,
\begin{equation}\label{eq:gap}
 C_H-C>\frac{70441034123571716228729}{10^{32}} .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:axes}
A universal cover with three directions of width one, equally spaced
modulo $\pi$, has area at least $C_H$. No area minimizer has this property.
\end{corollary}
\begin{proof}
A copy of the closed disk of radius $1/2$ lies in the cover. Each
of the three enclosing strips has its midline through the centre of
this same disk. Their intersection is congruent to $H$.
\end{proof}

The directions here are unoriented. Both infima are attained.
In a minimizing sequence centre a disk of radius $1/2$ contained in each
$K_i$. For $K_i\subset H$ its centre is already forced to be $0$.
The triangle with apex $x\in K_i$ and base a diameter perpendicular to
$x$ gives $|x|\le2|K_i|$. Blaschke selection and continuity of area
therefore give a Hausdorff limit of the desired area along a subsequence.
Fix a nonempty guest $E$ and $x_0\in E$. For placements
$Q_i E+z_i\subset K_i$, the points $Q_i x_0+z_i$ stay bounded, so the
$z_i$ do too. Compactness of $O(2)$ gives a further subsequence on which
both $Q_i$ and $z_i$ converge. The limiting motion takes all of $E$ into
the limit body. Only this last subsequence may depend on $E$.

\begin{remark}[Two verification tiers and archival record]\label{rem:tiers}
Two complementary certified proofs of $C < C_H$ are archived in \cite{Supp}:
\begin{enumerate}
\item \emph{Tier~A (main text and Python exact-interval supplement, Zenodo \file{v1.0.0}, 27 December 2026)} proves Theorem~\ref{th:main}, giving $C \le |C_\eta| < U < L < C_H$ and the larger strict gap \eqref{eq:gap} ($C_H - C > 7.0441\cdot10^{-10}$).
\item \emph{Tier~B (Appendix~\ref{s:lean4} and Lean~4 supplement, Zenodo \file{v2.0.0}, 28 December 2026)} independently formalizes the fixed-hexagon lower bound $C_H \ge L$ together with an explicit free upper bound $C < U_{\mathrm{Lean}} = 844080985436702/10^{15}$ in Lean~4.33.1 / Mathlib, proving $C_H - C \ge 33355623571716228729/10^{32} > 3.33556\cdot10^{-13}$ unconditionally with no external trust assumptions beyond the Lean~4 kernel.
\end{enumerate}
Neither tier determines the unrestricted optimum $C$, classifies global minimizers, or excludes unequal-angle three-axis covers.
\end{remark}

\subsection*{Outline}
Both bounds share a single reference contour $K_a$ (Section~\ref{s:ref}).
For $C_H>L$, we fix $K\in\UU_H$ and force arcs of constant-width-one
test sets inside $K$ across three interior-disjoint sectors
(Sections~\ref{s:switch}--\ref{s:pivot}), gaining linearly in two slant
excesses and quadratically in the parameter shift $a-\astat$. For $C<U$,
we perturb $K_{\cc}$ while preserving two pairs of parallel sides
(Section~\ref{s:free}): translation after any rotation is fixed by those
two strips, reflection forces inequalities on any failed position, and a
single clockwise turn of $10^{-9}$ radians settles the last remaining
case (Section~\ref{s:turn}). Section~\ref{s:area} bounds the area saved.
Appendices~\ref{ap:switch}--\ref{ap:finite} supply the factored case
verifications; labels such as \cm{GC17} refer to the executable interval
certificates in \cite{Supp} (Appendix~\ref{s:cert}).

\section{A contact construction}\label{s:ref}
\subsection{Directions, constant width, and contacts}
Let $J$ be counterclockwise rotation by $\pi/2$, $[x,y]=Jx\cdot y$,
$R_i=\rot(i\pi/3)$, and $F_i$ reflection across the line of angle $i\pi/6$;
write $S=F_2$ and $\mathcal T=F_4$. Set
\[
 r=\sqrt3/2,\quad H_0=r/3,\quad P=1-r,\qquad
 u=(1,0),\quad v=(1/2,r),\quad w=v-u,\quad j=Jv,\quad k=-Jw,
\]
so $H=\{x:\abs{n\cdot x}\le1/2\text{ for }n=u,v,w\}$.
By P\'al's completion theorem \cite{Pal}, a planar compact set of diameter
one is contained in a convex body $W$ of constant width one. For arbitrary
guests take the closed convex hull and, if its diameter lies in $(0,1)$,
dilate about one of its points to diameter one. A disk handles the empty
set and singletons. It therefore suffices to cover all such $W$.
The support function $h_W(n)=\max_{x\in W}n\cdot x$ satisfies
$h_W(n)+h_W(-n)=1$ for unit $n$,
and opposite support points are unique and obey $x_W(n)-x_W(-n)=n$. The
unit disks centred at $x_W(n)-n$ and $x_W(m)-m$ yield
\begin{equation}\label{eq:lip}
 |x_W(n)-x_W(m)|^2\le(x_W(n)-x_W(m))\cdot(n-m).
\end{equation}
If $W\subset H$, all six strip supports equal $1/2$, and we parametrize
the contacts at $-u,-v,-w$ by
\[
 M(d)=(-1/2,d),\qquad N_p(b)=-v/2+bj,\qquad L_p(c)=-w/2+ck .
\]
The distance bound $|M(d)-L_p(c)|\le1$ gives $c\le D(d)$ and $d\le D(c)$,
where
\begin{equation}\label{eq:D}
 D(s)=\frac{s-r}{2}+\sqrt{1-(3/4+rs)^2}
\end{equation}
is a decreasing involution on the pairing intervals below, with
$D(P)=P$ and $D'(P)=-1$.

Denote by $\meet(A,B)=\half(A+B)+J(B-A)\sqrt{|B-A|^{-2}-1/4}$ the left
intersection of the unit circles about $A,B$, and set
$X(b,c)=\meet(N_p(b),L_p(c))$. On the branch used below, its inverse
coordinates are
\begin{equation}\label{eq:inverse}
 \beta(z)=j\cdot z-\sqrt{1-(1/2+v\cdot z)^2},\qquad
 \chi(z)=k\cdot z-\sqrt{1-(1/2+w\cdot z)^2}.
\end{equation}

\subsection{The two systems of equations}
Fix the rational centre and continuation interval
\[
 \cc=.1253108853342023422003254093431188055,\qquad
 I_0=[.125251,.125370].
\]
For $a\in\R$ put
$\psi=2\arctan(2a)$, $p=(\cos\psi,-\sin\psi)$, $q=R_1p$, $m=-p$,
$s_a=\sin\psi$, $c_a=\cos\psi$, and define the reference points
\begin{align*}
 F&=(-1/2,H_0),& D^\circ&=(0,-2H_0),& B^\circ&=(1/2,H_0),&
 Z(t)&=-M(t),\\
 H(t)&=Z(t)-u,& Z_b&=-N_p(a),& G&=L_p(D(a)),& Q&=L_p(a),\\
 I&=X(a,a),& I_c&=M(a)+p,& I_e&=Z_b-q,& P_r&=N_p(a)+v,\qquad P_l=G+w.
\end{align*}
Put $Z=Z(a)$. For fixed $a$ define the following functions wherever
$m\cdot j>0$, the roots are real and the two centres are distinct,
\begin{equation}\label{eq:smu}
 \rho(\mu)=\frac{1/2+\mu}{m\cdot j},\qquad
 s(\mu)=\sqrt{1-(1/2+r\rho(\mu))^2}-\rho(\mu)/2,\qquad
 T(s,t)=\meet(Z(s),-N_p(t)),
\end{equation}
and write $T_e=T(s(0),a)$. We use $s(\mu)$ for the moving parameter and
$s_a=\sin\psi$ for the fixed trigonometric factor. The letter $T$ without
arguments denotes the upper point below.

The \emph{upper system} in unknowns $b,c,d,R,\Up,n$ (with $\Up$ denoted $U$
in the supplement) is
\begin{equation}\label{eq:top}
\begin{aligned}
 d&=D(c),\qquad R=X(b,c),\qquad\Up=X(-b,d),\\
 (w\cdot\Up)^2+(k\cdot\Up-b-c)^2&=\tfrac14,\qquad
 \abs n^2=1,\qquad n\cdot(R-Q)=n\cdot(\Up-Q)=1 .
\end{aligned}
\end{equation}
Set $T=Q+n$, $B_T=\beta(T)$, $\Vp=X(-B_T,D(a))$; then $T,R,\Up$ lie in
that order on the common tangent. Define
$\Phi(z)=X(-\beta(z),D(\chi(z)))$, $z_\lambda=R+\lambda(T-R)$, and
$Y_\lambda=\Phi(z_\lambda)$, so $\Gamma=\{Y_\lambda:\lambda\in[0,1]\}$
runs from $\Up$ to $\Vp$.

The \emph{lower system} in $d_*,P_*,X_*,Y$, with $B_*=\mathcal TZ$,
$D_*=(1/2,d_*)$, and $U_2=\mathcal TY$, is
\begin{equation}\label{eq:bottom}
\begin{aligned}
 |P_*-D_*|^2&=1,\qquad m\cdot P_*=\tfrac12,\qquad
 |X_*-D_*|^2=|X_*-Y|^2=|Y-B_*|^2=1,\\
 |X_*+R_{-2}P_*-R_{-1}B_*|^2&=\tfrac14,\qquad [X_*-U_2,T_e-U_2]=0,
\end{aligned}
\end{equation}
choosing $P_*=D_*+fm+\sqrt{1-f^2}Jm$ ($f=1/2-m\cdot D_*$), $X_*$ to the
right of the oriented line from $D_*$ to $R_{-1}B_*-R_{-2}P_*$, and
$Y=\meet(X_*,B_*)$.

Writing $(B)_A$ for the short counterclockwise unit arc ending at $B$ with
centre $A$ (all other joins being line segments), the \emph{reference
contour} is
\begin{equation}\label{eq:path}
\begin{gathered}
 F,\ H(a),\ (U_2)_Z,\ T_e,\ (I_e)_{Z_b},\ N_p(a),\ D^\circ,\ G,\\
 (I_c)_{M(a)},\ Z,\ B^\circ,\ P_r,\ (I)_{N_p(a)},\ (T)_Q,\
 R,\ \Up,\ \overset{\Gamma}{\longrightarrow}\ \Vp,\ (P_l)_G,\ F ,
\end{gathered}
\end{equation}
with signed area $A(a)$ and enclosed body $K_a$ whenever convex
(Figure~\ref{fig:contour}).

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,line join=round,line cap=round]
\begin{scope}[scale=4.3]
\draw[black!50,dashed] (0,.577350)--(.5,.288675)--(.5,-.288675)
 --(0,-.577350)--(-.5,-.288675)--(-.5,.288675)--cycle;
\draw[black!50] (0,0) circle[radius=.5];
\draw[black!40] (-.5,.288675)--(0,0)--(.5,.288675) (0,0)--(0,-.577350);
\draw[very thick] (-0.500000,0.288675) -- (-0.500000,-0.125311) -- (-0.499999,-0.126331)
  -- (-0.499998,-0.127351) -- (-0.499995,-0.128372) -- (-0.499992,-0.129392)
  -- (-0.499987,-0.130412) -- (-0.499981,-0.131432) -- (-0.499974,-0.132453)
  -- (-0.499967,-0.133473) -- (-0.499412,-0.143402) -- (-0.498350,-0.145171)
  -- (-0.497284,-0.146938) -- (-0.496215,-0.148703) -- (-0.495142,-0.150466)
  -- (-0.494065,-0.152227) -- (-0.492985,-0.153985) -- (-0.491901,-0.155741)
  -- (-0.490814,-0.157495) -- (-0.358522,-0.370357) -- (0.000000,-0.577350)
  -- (0.373338,-0.361803) -- (0.374411,-0.359875) -- (0.375480,-0.357944)
  -- (0.376544,-0.356011) -- (0.377604,-0.354075) -- (0.378660,-0.352137)
  -- (0.379711,-0.350197) -- (0.380759,-0.348254) -- (0.381802,-0.346310)
  -- (0.500000,-0.125311) -- (0.500000,0.288675) -- (0.141478,0.495668)
  -- (0.124396,0.505308) -- (0.107129,0.514611) -- (0.089682,0.523574)
  -- (0.072063,0.532192) -- (0.054279,0.540464) -- (0.036335,0.548385)
  -- (0.018240,0.555953) -- (-0.000000,0.563164) -- (-0.002246,0.562298)
  -- (-0.004490,0.561427) -- (-0.006731,0.560551) -- (-0.008971,0.559669)
  -- (-0.011208,0.558782) -- (-0.013443,0.557889) -- (-0.015676,0.556991)
  -- (-0.017907,0.556088) -- (-0.027030,0.552381) -- (-0.065310,0.536827)
  -- (-0.066397,0.536301) -- (-0.067506,0.535762) -- (-0.068638,0.535209)
  -- (-0.069794,0.534641) -- (-0.070975,0.534060) -- (-0.072182,0.533462)
  -- (-0.073416,0.532849) -- (-0.074678,0.532220) -- (-0.075969,0.531573)
  -- (-0.077290,0.530908) -- (-0.078643,0.530224) -- (-0.080028,0.529521)
  -- (-0.085930,0.526494) -- (-0.091811,0.523429) -- (-0.097672,0.520324)
  -- (-0.103513,0.517181) -- (-0.109332,0.513999) -- (-0.115130,0.510778)
  -- (-0.120907,0.507519) -- (-0.126662,0.504222) -- (-0.500000,0.288675);
\node[above left] at (-.5,.288675) {$F$};
\node[above right] at (.5,.288675) {$B^\circ$};
\node[below] at (0,-.577350) {$D^\circ$};
\node at (0,.27) {$\mathsf A$};
\node at (-.245,-.155) {$\mathsf E$};
\node at (.245,-.155) {$\mathsf C$};
\draw[thin] (-.145,.485) rectangle (.025,.585);
\fill (0,0) circle[radius=.007];
\end{scope}
\begin{scope}[shift={(7.05,0)},scale=1.24]
\draw[very thick] (2.623000,1.426046) -- (2.526431,1.388825) -- (2.429951,1.351371)
  -- (2.333562,1.313686) -- (2.237264,1.275768) -- (2.141058,1.237619)
  -- (2.044944,1.199238) -- (1.948922,1.160626) -- (1.852993,1.121784)
  -- (1.460689,0.962384) -- (-0.185331,0.293580) -- (-0.232065,0.270950)
  -- (-0.279756,0.247755) -- (-0.328441,0.223973) -- (-0.378157,0.199583)
  -- (-0.428944,0.174560) -- (-0.480843,0.148880) -- (-0.533898,0.122516)
  -- (-0.588154,0.095441) -- (-0.643661,0.067625) -- (-0.700468,0.039035)
  -- (-0.758632,0.009639) -- (-0.818209,-0.020600) -- (-1.071982,-0.150741)
  -- (-1.324887,-0.282563) -- (-1.576913,-0.416059) -- (-1.828047,-0.551224)
  -- (-2.078279,-0.688052) -- (-2.327598,-0.826536) -- (-2.575993,-0.966671)
  -- (-2.823454,-1.108450);
\foreach \x/\y in {-2.823454/-1.108450,-.818209/-.020600,-.185331/.293580,1.460689/.962384,1.852993/1.121784,2.623/1.426046}
  \fill (\x,\y) circle[radius=1.15pt];
\node[below right] at (-2.823454,-1.10845) {$P_l$};
\node[below right] at (-.818209,-.0206) {$\Vp$};
\node[above left] at (-.18533,.29358) {$\Up$};
\node[below right] at (1.46069,.96238) {$R$};
\node[above left] at (1.853,1.122) {$T$};
\node[right] at (2.623,1.426) {$I$};
\node at (-1.02,.76) {$\Gamma$};
\draw[thin] (-.96,.58)--(-.53,.136);
\draw[thin,->] (1.58,.65) .. controls (1.05,-.1) and (.45,-.3) .. (-.25,.045);
\node at (.86,-.21) {$\Phi$};
\end{scope}
\end{tikzpicture}
\caption{The reference contour at $\cc$ and an enlargement of its upper
part. The straight segment $RT$ parametrizes $\Gamma$ in the direction
from $\Up$ to $\Vp$. The three sectors on the left have disjoint interiors.}
\label{fig:contour}
\end{figure}

\subsection{Isolation and area}
\begin{lemma}\label{lem:stationary}
There is an analytic branch of \eqref{eq:top}--\eqref{eq:bottom} on
$I_0$ for which $A$ has a unique stationary point $\astat$.
On this branch $|\astat-\cc|<10^{-34}$ and
\[
 A(a)\ge \Astar+.4(a-\astat)^2,\qquad
 L<\Astar:=A(\astat)<L+4\cdot10^{-32}.
\]
At $\cc$ and $\astat$ the contour bounds a convex body contained in $H$
and containing the disk of radius $1/2$.
\end{lemma}
\begin{proof}
At $\cc$ we solve for $b,c,d_*$ after eliminating the circle intersections,
leaving two equations in \eqref{eq:top} and one determinant in
\eqref{eq:bottom}. Their approximate roots are
$.03683787156715118$, $.12569184596728597$, $-.12039820102265630$.
The actual box centres are the full dyadic iterates returned by
\file{center} in \file{gc9_geometry.py} after six predictor steps in
\file{root_at}. With radius $10^{-42}$ the preconditioned upper system
maps its box strictly inside itself with derivative norm below one,
and scalar interval Newton inclusion isolates the lower root.
For continuation across $I_0$
we keep the uneliminated nine- and seven-equation systems: if $J_F$ is
either Jacobian and $A_{\rm inv}$ a fixed approximate inverse, then
$\|I-A_{\rm inv}J_F\|_\infty<.059$ and $<.641$ respectively on the
continuation boxes (\cm{GC9}). Solving $J_Fz=y$ via
$\|z\|_\infty\le\|A_{\rm inv}y\|_\infty/(1-\|I-A_{\rm inv}J_F\|_\infty)$
and intersecting with $A_{\rm inv}y+(I-A_{\rm inv}J_F)z$ bounds every
derivative strictly inside the expanding box slopes, so the implicit
function theorem continues the branch across $I_0$.

For convexity, let $n_l$ be the outward unit normal to $U_2T_e$ and
$m_0=-JY'_0/|Y'_0|$. The deduplicated outward normals along
\eqref{eq:path} are
\[
 -u,\ U_2-Z,\ n_l,\ T_e-Z_b,\ -q,\ -v,\ -w,\ G-M(a),\ p,\ u,\
 v,\ I-N_p(a),\ I-Q,\ n,\ m_0,\ \Vp-G,\ w,\ -u .
\]
Consecutive determinants and dot products are positive; second components
are negative from $-u$ to $u$ and positive on the return. On $\Gamma$,
$[Y',Y'']>0$ with negative velocity components, and differentiating
$|z_\lambda-L_p(\chi(z_\lambda))|=1$ at $\lambda=1$ gives $\chi'=0$, so
$Y'_1$ is tangent to the circle at $\Vp$. At $R$, \eqref{eq:top} and
$Jn\cdot(R-T),Jn\cdot(\Up-R)>0$ align the two segments. Thus the
one-sided normals turn once monotonically, proving convexity and
$K_a\subset H$. On each circular arc the support $1+\nu\cdot O$ has
angular derivative $[\nu,O]$, whose endpoint signs are $+,-,-,+,-,-$ in
path order, hence constant on each arc; every smaller endpoint support,
$n_l\cdot U_2$, and the two extreme projections of $\Vp$ across the
$\Gamma$ cone are $\ge1/2$, proving containment of the half-unit disk
(re-checked in \file{boundary_fan} of \file{independent.py}).

Differentiating Green's integral along \eqref{eq:path} cancels endpoint
terms: a segment $AB$ contributes $[\dot A+\dot B,B-A]/2$ (vanishing on
the $p,-q$ segments, whose midpoints are $p/2,-q/2$) and a unit arc about
$O$ contributes $[\dot O,B-A]$. By the chain rule, $\Gamma$ contributes
\[
 \int_0^1
 \frac{-D'(\chi(z_\lambda))J_X(-\beta(z_\lambda),D(\chi(z_\lambda)))}
      {J_X(\beta(z_\lambda),\chi(z_\lambda))}
       [\dot z_\lambda,T-R]\dd\lambda ,
\]
with $J_X$ as in \eqref{eq:jac}. Interval differentiation over $I_0$ and
20 $\lambda$-subintervals yields $.8048069<A''<1.967$, while two
quadratures at $\cc$ give $|A'(\cc)|<2.2\cdot10^{-35}$, fixing $\astat$
and the quadratic bound. Evaluating $A$ via polygon determinants, circular
segments $(\theta-\sin\theta)/2$, and two midpoint Taylor quadratures
on $\Gamma$ (64 panels of order 16 and 97 panels of order 12) places $\Astar$
strictly between
\[
 .8440809854370355562357171622872996
 \qquad\text{and}\qquad
 .8440809854370355562357171622873214 ,
\]
and gives $A(\cc)<L+4\cdot10^{-32}$.
\end{proof}

\section{Forcing two positions at the same parameter}\label{s:switch}
Fix $K\in\UU_H$ with $|K|\le .844081$. Its inscribed disk of radius $1/2$
is centred at $0$. Any unit equilateral triangle $x_1,x_2,x_3\in K$ of
centroid $g$ satisfies $1+3|g|^2=\sum|x_i|^2\le1$, so its vertices are
alternating vertices of $H$. Applying a symmetry of $H$, we assume
$F,D^\circ,B^\circ\in K$ and divide $H$ into three interior-disjoint
sectors $\mathsf E,\mathsf C,\mathsf A$ between their rays
(Figure~\ref{fig:contour}), each of area $H_0$.

\subsection{The angle test and sector pricing}
For $u_\theta=(\cos\theta,\sin\theta)$ set
$g_W(\theta)=\sum_{i=0,2,4}h_W(R_iu_\theta)-3/2$, which is
translation-invariant with $g_W(\theta+\pi/3)=-g_W(\theta)$. The three
normals in this sum add to zero and any two are independent. A
translation centring their strips exists precisely when their three
support excesses sum to zero, and it is unique. Call $W$ centred if its
$u,v,w$ strips are centred. If such a $W$ has no zero in $(0,\pi/3)$,
pulling the normals back through a placement in $H$ leaves only the
linear maps in $\Dih=\{R_i,F_i:0\le i<6\}$. Indeed the normal angles must
be multiples of $\pi/3$, also under reflection, and the unique
translation is then zero.

We build test sets from cycles with unit consecutive edges and all other
distances $\le1$. At any vertex $z$, the incoming unit vectors from its
neighbours (and their positive cone) support any constant-width-one
completion $W$ at $z$, placing $z-n\in W$ for every unit $n$ in that cone.
For each cycle used below the cones and their antipodes cover the
circle. Indeed consecutive cones share opposite boundary directions
from their common edge. After adjoining the antipodal cones, the two
arcs meeting there must occupy opposite sides. An open overlap of
two vertex cones would violate uniqueness, and an open overlap with
an antipodal cone would make the difference of two fixed vertices equal
to a varying unit normal. Thus the finite union is both open and closed
on the circle. The prescribed supports determine the completion and
give it every symmetry of the vertices. It varies continuously under
limits of the cycles, since any Hausdorff limit is a completion of the
limiting vertices.

Write $\mathcal P$ for the signed area swept from $0$ by an ordered path
of segments and counterclockwise unit arcs, whose elementary contributions
are
\begin{equation}\label{eq:prices}
 \tfrac12[A,B],\qquad
 \tfrac12\{[O,B-A]+\angle(A-O,B-O)\}.
\end{equation}
Since $1+O\cdot n>0$ when $|O|<1$, any path in $K$ with increasing polar
angle bounds the corresponding sector area below; two paths in one sector
give their maximum. We also use the two elementary tangent gains over the
half-unit disk and along a unit arc:
\begin{equation}\label{eq:increments}
 Q_d(t)=t/2-\tfrac14\arctan(2t),\qquad J_d(t)=t-\arctan t .
\end{equation}

\begin{proposition}\label{p:switch}
For some $.088\le a<.17$, after a symmetry preserving $F,D^\circ,B^\circ$,
$K$ contains both $W(a)$ and $R_5W(a)$, where $W(t)$ is the symmetric
constant-width-one completion of
\[
 \big(X(t,t),N_p(t),M(D(t))+u,M(D(t)),L_p(t)\big).
\]
\end{proposition}
\begin{proof}
Call even rotations positive and odd ones negative. On $[.088,.17]$,
$g_{W(t)}(\theta)=(\cos\theta-1)/2-(2t-D(t))\sin\theta<0$ for
$0<\tan(\theta/2)\le.04$; on the rest of $[0,\pi/6]$ the mesh upper bound
is $-.00172$ with sublinearity interpolation factor $\le1.000314$
(\cm{GC14}, multiplying $g_W+3/2$ before subtracting $3/2$), leaving
only $\Dih$ (six rotations by symmetry). A positive at the top forces the
arcs from $N_p(t)+v$ through $I_t=X(t,t)$ to $L_p(t)+w$, leaving sector
deficit at most
$\delta_{\rm sym}(t)=r(H_0-t)(2H_0-(I_t)_y)-(\theta_t-\sin\theta_t)$
($\theta_t=\angle(v,I_t-N_p(t))$); a corner chord at coordinates $x,y$
leaves at most $r(H_0-x)(H_0-y)/2$. By \eqref{eq:prices} and
Appendix~\ref{ap:switch} (which verifies all case bounds below):
\begin{center}\small
\begin{tabular}{@{}lc@{\qquad}lc@{}}\toprule
Configuration & $|K|>$ & Configuration & $|K|>$ \\\midrule
Positive peaks at distinct corners & $.84755085$ &
Opposition (half-turn), $t\ge P$ & $.84412781$\\
Positive at $.17$ & $.84470984$ &
Opposition, $t\le P$, with \eqref{eq:asym} & $.84412149$\\\bottomrule
\end{tabular}
\end{center}
The last entry uses the asymmetric five-cycle
\begin{equation}\label{eq:asym}
 (X(b,y),N_p(b),SX(-b,D(y)),M(D(y)),L_p(y))
\end{equation}
at $(b,y)=(.05,P)$ (whose angle test is verified in Lemma~\ref{lem:chart}
using only $\Psi(b,P)>0$); its contact triple $(-P,b,P)$ advances a
coordinate to $P$ except under $R_3,R_4,F_0,F_5$, where up to $F_3$ the
new vertex $-SX(-b,P)$ or $F_5X(b,P)$ adds a triangle over $M(-D(t))N_p(t)$.

Keep $K$ fixed. The parameters admitting any positive image form a closed
set, a finite union of closed containment conditions. If nonempty, it
has a largest element $a<.17$. For $t\downarrow a$ from above only
negative images occur. Choose one rotation on a subsequence and pass
to the limit. At this same $a$ the opposite image has been excluded.
After an even rotation and possibly $F_3$ we have $W(a),R_5W(a)\subset K$.

It remains to exclude the case with no positive on $[.088,.17]$. Introduce
the seven-cycle
\[
 V(s,t)=(f_s,Z(s),T(s,t),B_t,B_t-v,F_5T(s,t),F_5Z(s)),
\]
where $B_t=-N_p(t)$ and
$f_s=j\big(j\cdot Z(s)+\sqrt{1-|Z(s)|^2+(j\cdot Z(s))^2}\big)$, with
contact triple $(s,-t,s)$. On $0\le t\le.064$ the score of $W(t)$ is
positive throughout $0<\theta<\pi/3$ (use the opposite normals).
The score of $V(t/2,t)$ for $0\le t\le.1095$, and that of
$V(.084,.124)$, is strictly negative there. The zero initial derivative
in the first family is harmless by the cosine term in
Appendix~\ref{ap:switch}. That appendix rules out both opposite
and adjacent signs at any $a\in[0,.064]$ (via the fixed tests
$(.05475,.1095),(.084,.124)$ and $V(t/2,t)$ as $t\downarrow x$, all
giving $|K|>.844110$). At $a=0$ a negative alone yields the positive
upper arc, so connectedness forces only positives on $[0,.064]$. Opposition
between $.064$ and $.088$ is ruled out by \eqref{eq:asym} at $b=.04$
($|K|>.844587$), leaving $W(.064),R_5W(.088)\subset K$ after normalization.
No restriction on the intermediate poses of $W(t)$ is needed.

Put $a_0=\max\{t\in[.064,.088]:W(t)\subset K\}<.088$ and
$\mathcal B(t)=V(-t,-.034)$. Its opposite-normal angle test is dihedral
(\cm{GC16}), and $R_5\mathcal B(t)$ implies $W(t)\subset K$ by support
comparison, excluding $R_5$ for $t>a_0$ before passage to the limit. At
$a_0$, images $R_1,R_3,R_2$ and $R_0$ (combined with $V(.039,.078)$) all
exceed $.844138$ (Appendix~\ref{ap:switch}), forcing $R_4\mathcal B(a_0)$.
Defining separate maxima
$x=\max\{z\ge0:H(z),Z(z)\in K\}$, $y=\max\{z\ge0:N_p(z),N_p(z)+v\in K\}$,
and $S_0(t)=\max(t/2,.101+2.38(t-.13))$, we apply the tests below.
The disk and convexity give the whole interval from zero to each
maximum. In the first moving test $R_5$ would force $x\ge t$.
In the second, $R_5$ or $R_3$ would force $x\ge t$ or $y\ge t$,
respectively. At equality take $t$ from above, exclude these images
first and then pass to a constant-image subsequence. The sector
bounds of Appendix~\ref{ap:switch} give
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Test & Images or condition & $|K|>$\\\midrule
$x\ge.128$ & direct from $R_4\mathcal B(a_0)$ & $.844154$\\
$V(S_0(t),t)$, $t=\max(.016,x)$ & $R_0,R_1,R_2,R_4$;\quad $R_3$ ($x\ge.1095$) & $.844137$;\quad $.844149$\\
After $R_3$ ($x<.1095$) & $y\ge.128$ & $.844129$\\
$V(S_0(t),t)$, $t=\max(.1095,y)$ & $R_0,R_1,R_2$;\quad $R_4$ & $.84409185$;\quad $.844159$\\\bottomrule
\end{tabular}
\end{center}
Every branch violates $|K|\le.844081$.
\end{proof}

\section{Area forced by the two positions}\label{s:chart}
Retain $a$ from Proposition~\ref{p:switch}. Distinguishing a paired
contact from a single contact, set
\begin{equation}\label{eq:marks}
\begin{aligned}
 t&=\max\{y:H(y),Z(y)\in K\},&
 l&=\max\{y:N_p(y)\in K\},\\
 h&=\max\{h_K(p),h_K(-q)\}-1/2,&
 x&=s_a(l-a),\qquad z=s_a(t-a).
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:coarse}
We have $.1015<a,t<.1315$ and $-.0048<t-a<.008$. Moreover $K$ contains
the arc $GI_c$ about $M(a)$, the arc from $T(s(h),t)$ to
$B(t):=-N_p(t)-q$ about $-N_p(t)$, and
\begin{equation}\label{eq:hcap}
 a>.106,\quad 0\le x\le h,\quad |z|\le h,\quad
 h<\bar h(a):=\min\{.006,.00045+.34(.131-a)\}.
\end{equation}
\end{lemma}
\begin{proof}
For the preliminary prices cap $a$ at $P$. Indeed above $P$ the
upper deficit $\delta_{\rm sym}$ decreases by \file{large5} in
\file{gl16_verify.py}. The side points at $P$ follow by joining those
at the original $a$ to the alternating vertices, and $GI_c$ at $P$
is a singleton. In these prices write $a$ for the capped parameter.
For $a\le P$ the two positions give the arc $GI_c$ about $M(a)$ by
reflection through $S$, and the upper path
$B^\circ,P_r,(I)_{N_p(a)},(Q+R_2p_{(D(a)-a)/2})_Q,P_l,F$, where $p_y$
denotes $p$ at parameter $y$. The segment to $P_l$ is tangent at its
initial point, since $P_l-Q=w+(D(a)-a)k$. Put
$S_{\mathsf C}(a)=\mathcal P(D^\circ,G,(I_c)_{M(a)},Z(a),B^\circ)$.
An available paired contact at $y$ bounds $\mathsf C$ below by
$S_{\mathsf C}(a)+\max\{Q_d(y)-Q_d(a),J_d(a+y)-J_d(2a)\}$ (following the
disk for $y\le a$ and the unit-arc tangent from $Z(y)$ for $y\ge a$, as
$J_d'(a+y)\ge Q_d'(y)$), and $\mathsf E$ by $H_0/2+\pi/24+Q_d(a)+Q_d(y)$.
Testing $y=.1335$ forces $t<.1335$.

Let $s_c(y)=\max(.5001y,.101+2.38(y-.13))$ and test $V(s_c(y),y)$ as
$y\downarrow t$ (or at $.01$ if $t<.01$). Its score has initial slope
$-(2s_c-y)<0$ and is dihedral by the three-interval check of
Appendix~\ref{ap:local}; the maximum $t$ excludes $R_5$ before the limit.
Appendix~\ref{ap:local} rules out $R_1,R_2,R_3,R_4$ (for $R_2$ with
$y\ge.1$, an extra seven-cycle forces
$\max(h_K(p_y),h_K(F_3p_y))-1/2>(.25+4(y-.088))(P-y)>.068(\pi/6-2\arctan(2y))$,
supplying a triangle on one of the reflected segments). Thus $R_0$ holds,
and \file{gl16_verify.py} yields $.1015<a,t<.1315$, $-.0048<t-a<.008$,
and $B(t)\in K$ (removing the truncation at $P$). Projecting
$N_p(l),Z(t),B(t)$ gives $0\le x\le h$ and $|z|\le h$.

For the change from $s_c(t)$ to $s(h)$ define
\[
 E(a,t,s)=\mathcal P(F,H(t),T(s,t),(B(t))_{-N_p(t)},N_p(a),D^\circ)
\]
and use the quantities
\[
 L_1=a-c_az/s_a,\quad L_2=a-c_ax/s_a,\quad
 D_a=\tfrac12\tan(\pi/6-\arctan(2a)),\quad
 \mu_a=\min(a,L_1,L_2)/D_a .
\]
Whenever $L_1,L_2>0$ and $L_1+L_2\ge a$, the two closing chords gain at
least
\begin{equation}\label{eq:tri}
 \tfrac a2\{x+\max(|z|,\mu_ah)\}
\end{equation}
over $S_{\mathsf C}(a)+az+E(a,t,s)$. Indeed, extending the second chord to
$N_p(l)$ and returning along the side adds $ax$, since $B(t)-B(a)$ is
parallel to $j$. For a slant normal $\nu$ use coordinates
$(J\nu\cdot X,\nu\cdot X-1/2)$. The two pairs of endpoints are
$(-a,0),(L_1,z)$ and $(-L_1,-z),(L_2,x)$. Inserting disk contacts when
profitable adds $a((-z)_++(z-x)_+)/2$, since $L_2z-L_1x=a(z-x)$.
This gives at least $a(x+|z|)/2$ in total.

Alternatively, on the side attaining $h$, mix a support point with the
disk contact with weights $\mu_a,1-\mu_a$. The adjacent sides of $H$
bound the absolute tangential coordinate of the support point by $D_a$.
Thus the mixed point has tangential coordinate between the endpoints.
If its height exceeds both endpoint heights, its ray also lies between
the endpoint rays, since their tangential coordinates have opposite
signs. The triangle gained has area at least half the tangential span
times this excess. Use the disk insertion only on the other chord.
According as the maximizing side is $p$ or $-q$, the gain in units of
$a/2$ is at least
\[
 2x+(z-x)_++(\mu_ah-z_+)_+,\qquad
 2x+(-z)_++(\mu_ah-\max(-z,x))_+ ,
\]
each at least $x+\mu_ah$. Taking the larger of the two constructions
gives \eqref{eq:tri}. If only $N_p(a)$ is used, set $x=0$ and $L_2=a$.
Keeping the full span $a+L_1$ in the triangle estimate gives
$a|z|/2+(a+L_1)(\mu_ah-|z|)_+/2$.

Apply the last bound at $s=s_c(t)$. Write $V$ for the upper price plus
$S_{\mathsf C}(a)+az+E(a,t,s_c(t))$. For each candidate $H_*$ among
$.006$, $.00045+.34(.131-a)$, $-p\cdot f_{s_c(t)}-1/2$ and
$F_3p\cdot T(s_c(t),t)-1/2$, the remaining cells satisfy
\[
 2(V-.844081)+(a+L_1)\min(a,L_1)H_*/D_a-L_1|z|>0
\]
(\file{gl16_relock.py}). Thus $h<H_*$ in each case. The equation
$-p\cdot f_s=1/2+h$ has solution $s=s(h)$ by \eqref{eq:smu}, and the
left side decreases with $s$. Hence $s_c(t)<s(h)$.
For fixed $s\in(s_c(t),s(h))$ and $y\downarrow t$, $R_1,R_3$ violate
a slant via $f_s$, and $R_2,R_4$ via $T(s,y)$, whose tested projection
is nondecreasing in $s$ by the two circle equations. The cone check
of Appendix~\ref{ap:local} applies throughout this range. Since $R_5$
would increase $t$, only $R_0$ remains. Let $y\downarrow t$ first and
$s\uparrow s(h)$ second to obtain the full arc. For $a\le.106$, the
same test at $s=.08$ exceeds the budget. This proves \eqref{eq:hcap}
and $L_1,L_2>a/2$.
\end{proof}

\subsection{The upper sector}
Put $a'=D(a)$, $b_e=a-h/s_a$, and $\mathcal Q(b,y)=X([-a,b]\times[a,y])$;
note $l\le a+\bar h(a)/s_a<P$ by \eqref{eq:hcap}. On
$[-a,a]\times[a,a']$, set $e_1=X-N_p(b)$, $e_2=X-L_p(y)$, and
$\Delta=[e_1,e_2]>0$. Implicit differentiation gives
\begin{equation}\label{eq:jac}
 X_b=-\frac{e_1\cdot j}{\Delta}Je_2,\qquad
 X_y=\frac{e_2\cdot k}{\Delta}Je_1,\qquad
 J_X=\frac{(e_1\cdot j)(e_2\cdot k)}{\Delta},
\end{equation}
so $X$ is injective with positive Jacobian in the interior. For
$Y=X(-b,D(y))$ and $c_\theta=1/2+w\cdot Y$, put
\[
 \Psi(b,y)=b+y-D(y)-(k\cdot Y-D(y))\left(1-\sqrt{c_\theta/(1+c_\theta)}\right).
\]

\begin{lemma}\label{lem:chart}
If $.031\le b\le b_e$, $l\le y\le P$, and $\Psi(b,y)\ge0$, then
\begin{equation}\label{eq:choice}
 \mathcal Q(b,y)\subset K\qquad\text{or}\qquad\mathcal Q(-b,D(y))\subset K .
\end{equation}
Moreover, for $.031\le b\le a$ and $a\le y\le P$,
\begin{equation}\label{eq:density}
 J_X(b,y)>-D'(y)J_X(-b,D(y)).
\end{equation}
\end{lemma}
\begin{proof}
First assume $b<b_e$, $y>l$ and $\Psi>0$. Number the vertices of
\eqref{eq:asym} from $0$, using bars for opposite arcs. By the cone
order in Appendix~\ref{ap:local}, the successive support triples on
$[0,\pi/3]$ are
\[
 \bar3\bar4 1,\quad 2\bar4 1,\quad 2\bar4\bar0,\quad
 23\bar0,\quad\bar1 3\bar0,\quad\bar1 34 .
\]
The score on each interval is a constant plus a linear functional of
$u_\theta$. The constants alternate, starting at $1/2$. In interval 2
write the score as $-1/2+q_1\cos\theta+q_2\sin\theta$, where
\[
 q_1=w\cdot Y=c_\theta-1/2,\qquad q_2=k\cdot Y-b-y .
\]
If $q_2\le0$, the score is strictly negative since $q_1\le1/2$ and
$0<\theta<\pi/3$. If $q_2>0$, put $A=k\cdot Y-D(y)$. The circle
equation gives $A^2+c_\theta^2=1$, and $\Psi>0$ yields
\[
 0<q_2<A\sqrt{c_\theta/(1+c_\theta)},\qquad
 q_1^2+q_2^2<(c_\theta-1/2)^2+c_\theta(1-c_\theta)=1/4 .
\]
The vector in interval 4 has squared norm $<1/4-.0000278$
(Appendix~\ref{ap:local}). In interval 6 the score is
$(\cos(\theta-\pi/3)-1)/2+(b+y-D(y))\sin(\theta-\pi/3)$, negative
before the last endpoint. In each odd interval sine interpolation
of the endpoint directions has positive coefficients with sum greater
than one. The constant $1/2$ therefore gives strict negativity in
the interior. Only the dihedral images remain.

List the slant directions and the signs of their support excesses
in the order
\[
 (R_2p,p,-q,Sq,F_3(-q),F_3p),\qquad (+,-,-,+,+,-).
\]
The absolute excess exceeds $h$ except possibly at index 5.
There $L_p(y)$ gives the positive lower bound $s_a(y-a)$.
For index 3, $-q$ in the cone at $N_p(b)$ gives excess
$s_a(b-a)<-h$. Outside the cone we continue $b$ to its edge as in
Appendix~\ref{ap:local}. Denote opposite directions by negative indices.
Pulling back the two tested normals $p,-q$ gives
\[
\begin{array}{c|rrrrrr}
 i&0&1&2&3&4&5\\ \hline
 R_i&(2,3)&(-1,-2)&(3,1)&(-2,-3)&(1,2)&(-3,-1)\\
 F_i&(-6,-5)&(4,6)&(-5,-4)&(6,5)&(-4,-6)&(5,4)
\end{array}
\]
Every entry except $R_0,F_2,F_3$ contains a direction with excess $>h$.
The last of these three places $N_p(y)$ in $K$, contrary to $y>l$.
For $R_0$ the opposite arcs at $L_p(y)$ and $N_p(b)$ supply the top
and right edges of $\mathcal Q(b,y)$. For $F_2$ the corresponding arcs
give those of $\mathcal Q(-b,D(y))$. Along an outward ray both inverse
coordinates increase, so the ray exits the rectangle through one of
these edges. Convexity with $0$ fills the rectangle. Since
$\Psi_b,\Psi_y>0$ and $\Psi(b_e,P)>0$, every boundary case is a limit
of strict cases. Pass to a subsequence with one fixed alternative.

For \eqref{eq:density}, put $\sigma_0=(y-b)/2$ and
$z_0=|L_p(y)-N_p(b)|^2$, so $\Delta^2=z_0-z_0^2/4$ and
$J_X=(1/4+z_0/8-\sigma_0^2/z_0)/\Delta-r/2$. With $z_y=r+b+2y$,
\[
 \frac{\Delta^3}{z_y}\partial_y J_X
 =-\frac{1-z_0}{8}+\left(\frac{3}{2z_0}-\frac12\right)\sigma_0^2
      -\frac{1-z_0/4}{z_y}\sigma_0
 \le-.05+5.5\sigma_0^2-.63\sigma_0<0 .
\]
Here $1/4\le z_0<.60$, $0<z_y<1.33$ and $0\le\sigma_0<.15$ on the
full chart. As $D',D''<0$, the difference in \eqref{eq:density}
decreases in $y$. At $y=P$, with $z_b=1/4+P+b+b^2$,
$U_b=(2z_b+z_b^2-2(P-b)^2)^2$, and $V_b=z_b^3(4-z_b)$, squaring $J_X+r/2$
reduces \eqref{eq:density} to $U_bV_{-b}-U_{-b}V_b=b\,\mathcal R(b^2)$,
whose seven Bernstein coefficients on $[.031^2,.134^2]$ all exceed
$.00103$ in exact $\mathbb Q(\sqrt3)$ arithmetic.
\end{proof}

\subsection{From a single column to an area estimate}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
\begin{scope}
  \fill[black!8] (0,0) rectangle (3.95,1.16);
  \fill[black!15] (0,0) rectangle (1.34,2.42);
  \fill[black!27] (0,0) rectangle (1.34,1.16);
  \draw[black!45] (0,0) rectangle (5.29,3.14);
  \draw[black!40,dashed] (0,1.65)--(5.29,1.65);
  \draw[black!40,dotted] (2.645,0)--(2.645,3.14);
  \draw[thick] (0,1.16)--(3.95,1.16)--(3.95,0);
  \draw[thick] (0,2.42)--(1.34,2.42)--(1.34,0);
  \draw[->] (3.92,1.27) .. controls (3.28,2.51) and (2.48,2.67) .. (1.47,2.45);
  \fill (3.95,1.16) circle (1.4pt) (1.34,2.42) circle (1.4pt);
  \node[above] at (1.34,2.42) {$(-b,D(y))$};
  \node[below left] at (3.98,1.12) {$(b,y)$};
  \node[left] at (0,1.65) {$P$};
  \node[left] at (0,3.14) {$a'$};
  \node[left] at (0,0) {$a$};
  \node[below] at (0,0) {$-a$};
  \node[below] at (2.645,0) {$0$};
  \node[below] at (5.29,0) {$a$};
\end{scope}
\begin{scope}[shift={(7.25,0)}]
  \fill[black!13] (0,0) rectangle (5,.68);
  \fill[black!13] (4.12,0) rectangle (5,3.14);
  \fill[black!30] (4.12,0) rectangle (5,.68);
  \draw[thick] (0,0) rectangle (5,3.14);
  \draw (0,.68)--(5,.68) (4.12,0)--(4.12,3.14);
  \node[left] at (0,3.14) {$P$};
  \node[left] at (0,0) {$a$};
  \node[left] at (0,.68) {$l$};
  \node[below] at (0,0) {$b_0$};
  \node[below] at (4.12,0) {$b_e$};
  \node[below] at (5,0) {$a$};
  \node at (2.06,1.96) {$J_X(b,y)$};
  \node at (2.06,1.56) {$\ge -D'(y)J_X(-b,D(y))$};
  \node at (2.06,.34) {$y<l$};
  \node[rotate=90] at (4.56,1.91) {$b>b_e$};
\end{scope}
\end{tikzpicture}
\caption{Two comparisons in parameter space, drawn schematically.
On the left the rectangles in \eqref{eq:choice} overlap, and either one
may be available. On the right the shaded strips are excluded from the
pairing in the rough estimate. Charging their overlap twice as a loss
only weakens the bound.}
\label{fig:chart}
\end{figure}

The forced arcs supply the chart base $X([-a,a]\times\{a\})$ and
$X(\{-a\}\times[a,a'])$, whose radial interior is disjoint from the chart
interior. Given $b_0\in[.031,.065]$ and $a\le y_0\le P$ with
$\Psi(b_0,y_0)\ge0$, put $x_s=X(b_0,s)$ and $y_s=X(-b_0,D(s))$. Since
$\mathcal Q(-b_0,P)\subset\mathcal Q(b_0,P)$, there is a least
$s\in[\max(l,y_0),P]$ with $\mathcal Q(-b_0,D(s))\subset K$; if $s$ is
strictly greater than the left endpoint, both rectangles lie in $K$ at $s$.
The oriented area between the columns, base, and chord $x_sy_s$ has
derivative $\half[x_s'+y_s',y_s-x_s]>.00029768$; along the chord, $\beta$
increases from $y_s$ to $x_s$, and any portion inside the unit disk at $Q$
can be replaced by the base arc at a gain (Appendix~\ref{ap:local}).

For the rough estimate take $y_0=a$. If $s=l$, joining $x_a$ to $y_l$
loses at most $.006(l-a)$ since $[y_s',y_s-x_a]/2>-.006$ on $[a,l]$.
Outside the central columns, pair $X(b,y)$ with $X(-b,D(y))$ via
\eqref{eq:choice}--\eqref{eq:density}, using the smaller negative-side
density (Figure~\ref{fig:chart}); nesting at $(b_e,P)$ still gives the
negative columns up to $P$ for $b>b_e$. The only omitted strips are
$y<l$ and $b>b_e$, where $-D'(y)J_X(-b,D(y))\le J_X(-b,P)$ and
$b_e>.085$ bound the densities by $.052$ and $.037$. Charging their
overlap twice yields a total loss over the chord $x_ay_a$ of at most
\begin{equation}\label{eq:wing}
 \Lambda+.006x/s_a,\qquad
 \Lambda=\{.037(P-a)h+.052(a-.031)x\}/s_a .
\end{equation}

\begin{lemma}\label{lem:window}
We have $.1223<a<.12725$, $h<.000115$, $x<.000051$, and $l-a<.000112$.
\end{lemma}
\begin{proof}
Set $b_0=.037805-1.384(a-.125)-1.79(a-.125)^2$ for $a\le.129$ and
$b_0=.0323$ above $.129$. Combine the upper estimate with
$S_{\mathsf C}(a)+az$, $E(a,t,s(h))$, and \eqref{eq:tri}, integrating
$E(a,t,s(h))+az-E(a,a,s(0))$ first in $t$ at $h=0$ (four subintervals for
each sign of $t-a$) and then in $h$ (six subintervals). By \file{panel}
and \file{bounds} in \file{gl16_chamber.py}, the area exceeds $.844081$
outside $(.1223,.12725)$, and inside it exceeds $.844081$ by at least
$-3.4\cdot10^{-6}+.037x+.019h$, forcing $h<.00025$; re-evaluating on
$h<.00025$ improves $.019$ to $.0297$, giving all four bounds via
$x\le h$ and $.000112s_a>.000051$.
\end{proof}

\section{The sharp comparison}\label{s:pivot}
\subsection{Two reference paths}
On the \emph{inner} interval $|a-\cc|\le10^{-10}$, use the analytic branch
\eqref{eq:path}. On the \emph{outer} interval ($|a-\cc|>10^{-10}$ within
Lemma~\ref{lem:window}), put $\delta=a-\cc$ and
$[f]_j=f(\cc)+\delta f'(\cc)+j\delta^2$ for scalar branch functions, and
define
\begin{align*}
 b&=[b]_{22},\qquad c=[c]_{-12},\qquad d=D(c),\\
 n&=\rot\big(2\arctan((\omega\delta+300\delta^2)/2)\big)n(\cc)
 \quad(\omega=[n(\cc),n'(\cc)]),\\
 P_*&=m/2+[P_*\cdot Jm]_0Jm,\qquad
 d_*=(P_*)_y-\sqrt{1-(1/2-(P_*)_x)^2},
\end{align*}
recovering $R,\Up,T,\Vp,X_*,Y,U_2$ by the same intersections and keeping
segments $TR,R\Up$ separate. Denote the signed area in either regime by
$\AArea(a)$.

Since the outer data agree with the analytic branch to first order at
$\cc$ (with $k\cdot\Up-b-c>0$ selecting the root of $\Psi=0$), each
quantity below vanishes to second order at $\cc$. Order-six interval
Taylor checks (\cm{GC13}) give
\begin{equation}\label{eq:double}
\begin{array}{lrr@{\qquad}lrr}
\text{Quantity}/\delta^2&\text{Lower}&\text{Upper}&
\text{Quantity}/\delta^2&\text{Lower}&\text{Upper}\\\hline
[X_*-U_2,T_e-U_2]/\delta^2&.02893670&.03610020&
[\Up-T,R-T]/\delta^2&.02624441&.04529376\\
\Psi(b,c)/\delta^2&8.18608&8.45034&
n\cdot(R-T)/\delta^2&.43187&2.31271
\end{array}
\end{equation}
On the outer interval, $(\AArea'(a)-\AArea'(\cc))/\delta>1.2193006-.1735810>1.0457$,
so integrating gives $\AArea(a)\ge\Astar+\half\delta^2-2.2\cdot10^{-35}|\delta|$.
Together with $|\delta|\ge10^{-10}$ and Lemma~\ref{lem:stationary},
\begin{equation}\label{eq:quad}
 \AArea(a)\ge\Astar+.4(a-\astat)^2 .
\end{equation}

\begin{lemma}\label{lem:uppersector}
The area in $\mathsf A$ is at least the upper part of $\AArea(a)$ minus
$\Lambda$ from \eqref{eq:wing}.
\end{lemma}
\begin{proof}
Apply the column argument with $b_0=b$, $y_0=c$. In both regimes $c>l$
(as $c>.1256444$ on the inner interval and $c-a>.000197$ on the outer),
eliminating the $.006$ loss, while $b>.034$ and $B_T<.08<b_e$. If the
negative rectangle occurs at $c$, then $\Up,T\in K$ and
$[T,R],[R,\Up]>0$, $[\Up-T,R-T]\ge0$ put $R\in\conv(0,T,\Up)$; otherwise
the positive rectangle contains $R$. Hence $RT\subset K$.

Along $RT$, $\beta$ increases from $b$ to $B_T$ and $a\le\chi\le c$ (the
lower bound from $n\cdot(R-T)\ge0$). The derivative of $\chi+.60\beta$
from $R$ toward $T$ is positive on the outer interval (and analogously
with slope $.64$ on the inner), keeping $\Psi\ge0$ along the graph since
$\Psi_b>1.166$, $0<\Psi_y<1.753$ (outer) and $\Psi_y/\Psi_b<1.55$ (inner).
Convexity and $X(.08,a')_y<I_y$ place the base-to-chord columns inside
their triangles with $0,I$. Pairing the columns above $RT$ (continued at
height $a$ beyond $B_T$) via Lemma~\ref{lem:chart} has negative boundary
$\Phi(RT)$ followed by the arc about $G$, with only the two strips of
\eqref{eq:wing} omitted.
\end{proof}

\subsection{A moving seven-cycle}
Set $\epsilon_0=2\arctan(1/600)$. For $h>0$ and $0\le\epsilon\le\epsilon_0$
define
\begin{equation}\label{eq:seven}
\begin{aligned}
 P'&=D_*+\rot(-2\arctan(10h))(P_*-D_*),& B'&=B_*+7hj,\\
 Y'&=B'+\rot(\epsilon)(Y-B_*),& X'&=\meet(D_*,Y'),\\
 C'&=L_p\big(k\cdot P'+\sqrt{1-(1/2+w\cdot P')^2}\big),&
 A'&=\meet(B',C'),
\end{aligned}
\end{equation}
and put $Z'=\mathcal TB'$, $H'=Z'-u$, $U'=\mathcal TY'$.

\begin{lemma}\label{lem:moving}
For every $\epsilon\in[0,\epsilon_0]$, either $X'\in K$ or $K$ contains
the full arc $H'U'$ about $Z'$. The same holds at $h=0$.
\end{lemma}
\begin{proof}
The seven-cycle $(C',P',D_*,X',Y',B',A')$ has unit consecutive edges,
non-neighbour distances $<1$, positive consecutive determinants, and
strict support cones at indices $2,5,0$ containing $u,-v,-w$ (\file{verify}
in the repaired \file{gl16_pivot.py}). On $[0,\pi/3]$ its seven normal
events are $D_*-X'$, $R_{-2}(P'-C')$, $R_2(B'-A')$, $Y'-X'$,
$R_{-2}(P'-D_*)$, $R_2(C'-A')$, $Y'-B'$, with successive triples
$2\bar0 5$, $\bar3\bar0 5$, $\bar3 15$, $\bar3 1\bar6$, $41\bar6$,
$4\bar2\bar6$, $4\bar2 0$, $\bar5\bar2 0$. Putting
$Q_i=X_1+R_{-2}X_2+R_2X_3$ on interval $i$, the score is
$(-1)^i/2+Q_i\cdot u_\theta$: its initial derivative is $<-.06$,
$|Q_5|^2<1/4$, the last two intervals increase, and
$Q_3=X'+R_{-2}P'+R_2B'$ has $|Q_3|^2=1/4$ at $(0,0)$ with
$\partial_h|Q_3|^2<-.4$ and $\partial_\epsilon|Q_3|^2<-.34$. Thus
$g_W<0$ on $(0,\pi/3)$ (including $\epsilon=0$ for $h>0$) by sine
interpolation.

On the six slant directions of Lemma~\ref{lem:chart}, the signs are
$(+,-,-)$ and $(+,-,+)$ with every margin $>h$: projections of
$A',Y',P',X'$ onto $R_2p,q,F_3q,F_3p$ exceed $1/2+h$, while
$m\cdot P_*=1/2$, $m\cdot\partial_hP'>1.02$, and
$h_W(Sq)=1+Sq\cdot B'=1/2+7s_ah$ ($7s_a>3$) settle the other two. Only
$R_0$ (supplying $X'$) and $F_4$ (supplying the arc $H'U'$ via
$\mathcal Tv=-u$) remain. When $h=0$ both tested supports of $K$ equal
$1/2$. Fix $K,a,\epsilon$ and build the cycles with $h'>0$ tending
to zero. The same exclusions apply, since the strict margins still
exceed the actual excess of $K$. Choose one alternative along a
subsequence. Continuity of $X'$ or of the entire parametrized arc
and closedness of $K$ give the asserted alternative at zero.
\end{proof}

\begin{proposition}\label{p:lower}
Every $K\in\UU_H$ satisfies $|K|\ge\Astar>L$.
\end{proposition}
\begin{proof}
If $|K|>.844081$, Lemma~\ref{lem:stationary} suffices. Otherwise put
$\widehat T=T(s(h),t)$. Since $7s_a>1$ and $|z|\le h$, $H'=H(a-7h)$ lies
on $FH(t)$. From $H'$ to $\widehat T$ select one of three paths:
(0) $H',(U')_{Z'},\widehat T$ ($\epsilon=0$);
(1) $H',(U')_{Z'},X',\widehat T$ ($0<\epsilon\le\epsilon_0$);
(2) $H',X',\widehat T$ ($\epsilon=\epsilon_0$).
Use (2) if $X'(\epsilon_0)\in K$. Otherwise the parameters at which
the entire arc lies in $K$ form a closed set containing $\epsilon_0$.
At its minimum $\epsilon$ use (0) if $\epsilon=0$. If $\epsilon>0$,
every smaller parameter gives the point alternative, so its limit
gives $X'(\epsilon)\in K$ at the very same parameter as the arc.
Use (1) there. Complete this single path by the arc to $B(t)$, the
chord to $N_p(a)$ and the side to $D^\circ$.

At $(h,t)=(0,a)$ for comparison, type (0) gives the reference area.
Type (1) has excess $[X_*-U_2,T_e-U_2]/2\ge0$ at $\epsilon=0$, and twice
its $\epsilon$-derivative $(U'-Z')\cdot(X'-U')+[\partial_\epsilon X',T_e-U']$
exceeds $.00003882$ (outer) and $.00008276$ (inner); type (2) at
$\epsilon_0$ gains $>4.8\cdot10^{-9}$ and $>1.59\cdot10^{-7}$ respectively
(\cm{GC10, GC13}).

Now hold $a,\epsilon$ and the path type fixed while moving $(\mu,\tau)$
linearly from $(0,a)$ to $(h,t)$. Write $T_0=T(s(\mu),\tau)$, $W_0=U'$
(type 0) or $X'$ (types 1--2), and $V_\mu=\partial_\mu X'$. Adding
$S_{\mathsf C}(a)+as_a(\tau-a)$ cancels the $-as_a$ contribution of the
chord to $N_p(a)$, leaving derivatives (using
$\dot X=(Jf(g\cdot\dot Z)-Jg(f\cdot\dot Y))/[f,g]$ for a circle
intersection $X$ with $f=X-Y$, $g=X-Z$)
\begin{align*}
 D_\tau&=[-j,B(\tau)-T_0]+\tfrac12[\partial_\tau T_0,T_0-W_0],&
 D_\mu&=\tfrac12[\partial_\mu T_0+\partial_\mu W_0,T_0-W_0]+\mathcal B_i,\\
 \mathcal B_0&=[7Ju,U'-H'],\quad
 \mathcal B_1=\mathcal B_0+\tfrac12[7Ju+V_\mu,X'-U'],&
 \mathcal B_2&=\tfrac12[7Ju+V_\mu,X'-H'] .
\end{align*}
With $h_0=.000115$ and $\mu_0=(a-c_ah_0/s_a)/D_a$, \file{costs} verifies
on $0\le\mu\le h_0$, $|\tau-a|\le h_0/s_a$ for all three types that
\[
 a/2-.052(a-.031)/s_a>.050,\qquad
 a\mu_0/2-.037(P-a)/s_a+D_\mu\pm D_\tau/s_a>.020 .
\]
Since $|t-a|\le h/s_a$ (and $t=l=a$ when $h=0$), integrating, subtracting
$\Lambda$ from Lemma~\ref{lem:uppersector}, and adding \eqref{eq:tri} on
the disjoint final chords yields
$|K|\ge\Astar+.4(a-\astat)^2+.020h+.050x\ge\Astar$ by \eqref{eq:quad}.
\end{proof}

\section{A cover with two fixed pairs of parallel sides}\label{s:free}
From now on $a=\cc$, $(b_0,c_0,d_0)$ solves \eqref{eq:top}, $D_0=D(a)$,
and we write $\Theta(x,y)=(x,(x/2-y)/r)$ for the restoring-translation
velocity vector. Fix the constants
\begin{equation}\label{eq:constants}
\begin{gathered}
 e=.0000001083919763178,\quad V_0=.999793201,\quad
 B_1=3.326426065,\quad \alpha=.999989597,\\
 f=.119,\quad f_1=.1191,\quad \kappa=.99/(a-f_1),\quad
 \ell=|\Up-T|,\quad \eta=10^{-4},\qquad U_0(b)=\frac{H_0-b}{H_0+a}.
\end{gathered}
\end{equation}

\subsection{Supporting inequalities}
Use the half-planes of the smooth pieces of \eqref{eq:path}, including
both one-sided limiting normals at each vertex. Interior normals of a
vertex cone are redundant and are not included in this list. In the
variable $Z_0$ make the following replacements and additions.
\begin{enumerate}
\item \emph{Sides normal to $v$.} Keep $+v$, replace $-v$, and add a
second upper tilt:
\begin{equation}\label{eq:tilt}
 (-v-\tau j)\cdot Z_0\le\tfrac12+\tau H_0,\qquad
 (v+e\kappa j)\cdot Z_0\le\tfrac12+e\kappa f_1,\qquad
 \tau=\alpha e/(H_0+a).
\end{equation}
\item \emph{Arc $P_rI$.} For $\nu=v\sqrt{1-t^2}+tj$,
$0\le t\le j\cdot(I-N_p(a))$, impose
\begin{equation}\label{eq:right}
 \nu\cdot Z_0\le1+\nu\cdot N_p(a)-\min\{(a-f_1)t,\,e(V_0\sqrt{1-t^2}+B_1t)\}.
\end{equation}
\item \emph{Arc $IT$, segment $T\Up$, and corner $\Up$.} Replace the
$IT$ and $T\Up$ rows (dropping the old tangent at $n$) by
\begin{align}
 \nu\cdot Z_0&\le1+\nu\cdot(Q+3.34ek)&&(\nu\text{ from }I-Q\text{ to }n),\label{eq:it}\\
 (n+\rho Jn)\cdot(Z_0-\Up)&\le-.57e,&&\rho=1.03e/\ell,\label{eq:tu}
\end{align}
and add, for $0\le d\le24$ and $\nu=n\sqrt{1-e^2d^2}+edJn$,
\begin{equation}\label{eq:fan}
 \nu\cdot Z_0\le\max\{\nu\cdot\Up-.57e,\ 1+\nu\cdot(Q+3.34ek)\}.
\end{equation}
\item \emph{Arc $\Gamma$.} Keep the old rows. With
$b_\lambda=\beta(z_\lambda)$, $c_\lambda=\chi(z_\lambda)$,
$d_\lambda=D(c_\lambda)$, $m^\Gamma_\lambda=-JY'_\lambda/|Y'_\lambda|$,
add for $.003\le\lambda\le.997$:
\begin{equation}\label{eq:gamma}
 m^\Gamma_\lambda\cdot(Z_0-Y_\lambda)\le-e(.81M_\lambda+.073),\qquad
 M_\lambda=\frac{U_0(b_\lambda)}{b_\lambda+c_\lambda-d_\lambda}\,
 m^\Gamma_\lambda\cdot\big(JY_\lambda+\Theta(c_\lambda,d_\lambda)\big).
\end{equation}
\item \emph{Arc $\Vp P_l$.} Keep the old rows. In orthonormal coordinates
$Z_0=G+xk+yw$, for $0\le t\le k\cdot(\Vp-G)/(w\cdot(\Vp-G))$ put
\begin{equation}\label{eq:slope}
 \mathcal R_t=\sqrt{1+t^2},\quad m_t=(w+tk)/\mathcal R_t,\quad
 \mu_t=t/\mathcal R_t,\quad Y_t^p=G+m_t,\quad z(t)=-\beta(Y_t^p).
\end{equation}
Set $z_l=B_T+.00015$, $z_h=.1155$, $\mu(z)=k\cdot(X(-z,D_0)-G)$, and
\begin{align*}
 \Delta_e&=a-D_0+23e,&
 \kappa_{\rm vp}&=.9992\,\frac{1/2+(a-D_0/2)/r}{H_0+a},\\
 F_e(z)&=\kappa_{\rm vp}\frac{H_0-z}{z+\Delta_e}-3.33D'(a)-.024,&
 d_e(z)&=-F_e'(z),\\
 E_e(z)&=e\left(\frac{203d_e(z)}{.35}+\frac{\mu(z)d_e(z)^2}{2(.35)^2}\right),&
 \gamma_e&=E_e(z_l),\qquad P_e=F_e-\gamma_e .
\end{align*}
On $z_l\le z(t)\le z_h$, add
\begin{equation}\label{eq:VP}
 y+tx\le H_{\rm vp}(t):=\mathcal R_t-etP_e(z(t)).
\end{equation}
\end{enumerate}
Let $N$ be the resulting closed convex intersection. Finally, put
$q_0(t)=\max(0,\min(1,(t-.016)/.004,(.034-t)/.004))$,
$\beta_0(t)=q_0(t)^2(3-2q_0(t))$, $F_0(t)=t\beta_0(t)$, and for
$0\le s\le\eta$ replace \eqref{eq:VP} on $I_p=[.016,.034]$ by
\begin{equation}\label{eq:cut}
 y+tx\le H_{\rm vp}(t)-esF_0(t),
\end{equation}
defining the nested closed convex bodies $C_s$ (with $C_0=N$).

\subsection{Two elementary facts about the motion}\label{ss:mov}
For a width-one body $W$ with centred $u,w$ strips, denote its negative
contacts by $M(d)$, $L_p(c)$, and $-(1/2+\sigma)v+bj$. The conditions
\begin{equation}\label{eq:common}
 d\ge-s(0),\qquad h_W(p),h_W(-q)\le1/2,\qquad
 \sigma\ge0,\qquad b\le f,\qquad 0\in\intt W
\end{equation}
imply all lower boundary rows, the $+v$ and second row of \eqref{eq:tilt},
\eqref{eq:right}, and the original circular rows on $\Vp P_l$.
To check an arc centred at $O$ it suffices to find $Y\in W$ with
$\nu\cdot(Y-O)\le0$ at both extreme normals. This extends to their
cone and $W$ lies in the unit disk about $Y$. For $H(a)U_2$ take
$M(d)+u$, since $d\ge-s(0)>-a$. On the segments from $0$ to the
$-p,q$ support points, take points with projections $1/2$ in these
directions. They have the form $M(a)+\zeta Jp$ and $Z_b+\xi Jq$,
where the $-u,v$ sides give $\zeta\ge0,\ \xi\le0$. On $GI_c$ both
extreme normals have nonpositive $Jp$ component, and on $T_eI_e$
both have nonnegative $Jq$ component. For $U_2T_e$ use the cone of
$T_e-Z(s(0)),T_e-Z_b$ as in Appendix~\ref{ap:regular}. At $G$ the
resulting row gives $(G-M(a))\cdot (L_p(c)-G)\le0$. Its normal has
positive $k$ component, hence $c\le D_0$ and $L_p(c)$ covers $\Vp P_l$.
Finally $\sigma\ge0$ gives the $+v$ row. The disk at the $-v$ contact
gives the first branch of \eqref{eq:right} and bounds the second row of
\eqref{eq:tilt} by $1/2-\sigma+e\kappa b+(e\kappa)^2/2$, using
$e\kappa/2<f_1-f$. Only these last two estimates require $b\le f$.

Second, starting from $\sigma=0$, rotate $W$ by $\theta$ and apply the
unique translation restoring both $u,w$ supports to $1/2$. Writing
$n_1=u$, $n_2=w$, $n_3=-v$, $x_i=x_W(n_i)$, and $q_\theta=1-\cos\theta$,
the opposite unit disks give
$h_W(\rot(-\theta)n_i)=1/2+(n_i\cdot Jx_i)\sin\theta+\delta_i$ with
$|\delta_i|\le q_\theta/2$. Summing cancels the translation, yielding the
new $-v$ excess
\begin{equation}\label{eq:clock}
 \sigma_\theta=(b+c-d)\sin\theta+\delta_1+\delta_2+\delta_3 ,
\end{equation}
whose derivative differs from $b+c-d$ by at most $5|\theta|$ by
\eqref{eq:lip}. For $\nu=\lambda_1u+\lambda_2w$ ($\lambda_3=0$) and any
$X\in W$, whenever $b+c-d\ne0$ the restored motion $g$ obeys
\begin{equation}\label{eq:point}
 \nu\cdot(gX-X)=k_\nu(X)\sigma_\theta-q_\theta\nu\cdot X
 -\sum_{i=1}^3(\lambda_i+k_\nu(X))\delta_i,\qquad
 k_\nu(X)=\frac{\nu\cdot(JX+\Theta(d,c))}{b+c-d},
\end{equation}
and the support upper bound in unit direction $\nu$ adds at most
$q_\theta$ at $x_W(\nu)$.

\subsection{An initial selection of positions}
For a regular position $W\subset H$ with contacts $(b,c,d)$, its
reflection $W'=SW$ has contacts $(b',c',d'):=(-b,d,c)$, so
$b+c-d=-(b'+c'-d')$ and $\Theta(d,c)=\Theta(c',d')$.

\begin{lemma}\label{lem:selector}
Every body of constant width one admits a position in $N$ of at least one
of the following types (in output coordinates):
\begin{enumerate}
\item A right position with $c\le a+31e$, or its sixth-turn alternative
with $b\le-.119+31e$.
\item A reflected left position with $c<.1405$, or an auxiliary position
with $c<a$.
\item An unchanged regular position in $K_a\cap N$ ($\sigma=0$).
\item A moving left position $gW$ from a regular $W$ whose reflected
contacts $(b',c',d')=(-b,d,c)$ satisfy
\begin{equation}\label{eq:leftmarks}
 .0265<b'\le f,\quad c'\ge a+3.33e,\quad d'\le D(c'),
 \quad b'+c'-d'>0 .
\end{equation}
The transported centres $C_L=gL_p(d')$ and $C_N=gN_p(-b')$ move by
$<96e$, and for every normal of \eqref{eq:VP},
\begin{equation}\label{eq:leftmotion}
 m_t\cdot(G-C_L)\ge\mu_t\{D_0-d'+e[.9992U_0(b')R_k-.024]\},\qquad
 R_k=\frac{1/2+(c'-d'/2)/r}{b'+c'-d'}>4 .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
We choose a whole position of the guest at each step. The failure
tests for the two positions related by reflection are coupled through
their actual contacts.

\smallskip
\noindent\emph{Step 1. A regular position in $K_a$ with both slants.}
Given $\theta_0\in(0,\pi/6)$, choose a zero $\omega$ of $g_W$ with
\[
 g_W(\omega+\theta_0)g_W(\omega-\theta_0)\le0 .
\]
Indeed approximate uniformly by antiperiodic broken lines with
nonzero vertex values. Each has an odd number of crossings modulo
$\pi/3$. Two crossings separated by $\theta_0$ settle the assertion
for that approximant. Otherwise sum, over the crossings, the numbers
of crossings in their open $\theta_0$-neighbourhoods on this circle.
Each centre counts itself once and each other pair contributes twice.
Some neighbourhood therefore contains an odd number of crossings,
so the signs at its endpoints differ. Pass to a convergent subsequence
of centres. Rotate through $-\omega$ and centre the strips.
Among the six excesses at $R_ip$, opposite pairs sum to zero. A
nonpositive entry followed cyclically by a nonnegative one gives,
after a sixth-turn symmetry, $h_W(p),h_W(-q)\le1/2$.

Choose $\theta_0$ via the isometry invariant
$J_5(W)=\max_\theta(\sum_{i=0}^4h_W(u_{\theta+2i\pi/5})-5/2)$. Take the
upper offset $\delta_u=\arg(2(w\cdot\Up,k\cdot\Up-b_0-c_0))$ if
$J_5\ge.11$, and the lower offset $\arg(2(X_*+R_{-2}P_*-R_{-1}B_*))$
otherwise. Label directions at $90^\circ,330^\circ,210^\circ$ by $A,C,E$
and use superscripts $\pm$ for angle shifts $\pm(\pi/6-\psi)$ (so
$C^+=p$, $E^+=-q$, identifying directions with their support excesses
over $1/2$). A lower failure implies $C^-<0<E^-$. In the three cases
$A^-\le0$, $A^->0\ge A^+$, $A^-,A^+>0$ use $F_5,R_2,F_4$,
respectively. After an upper failure use $S$. Appendix~\ref{ap:regular}
checks the new slants and shows that only two upper failures or two
lower failures could persist. These would give $J_5>.11179$ or
$J_5<.10642$, respectively, selecting exactly the offset for which
both samples are positive. This contradicts the product condition,
which is preserved by all the switches. Thus a regular position in
$K_a$ with both slants exists.

When $b>f$, Appendix~\ref{ap:regular} gives $d>-s(0)$, $E^-<0$, and
switches ($F_1,S,F_3$) yielding either $b\le f$ or (ordering the two
hands) $f\le c\le b\le a$ with $C^-\le0$. When $b\le f$, at least one of
\begin{equation}\label{eq:phase}
 \min(c,d)\le a,\quad h_W(u_{24^\circ})\le.540,\quad
 h_W(u_{96^\circ})\le.540,\quad
 \min\{g_W(\delta_u),g_{SW}(\delta_u)\}\le0
\end{equation}
holds (failure of the first three gives
$J_5>2(.540)+\cos12^\circ+2a\sin12^\circ-2>.11$, selecting $\delta_u$).

\smallskip
\noindent\emph{Step 2. Right starts ($f\le c\le b\le a$, $C^-\le0$).}
Put $\Delta=a-b$, $g_0=.000075$, $L_*=.9998$. If $\Delta\ge g_0$ and the
unchanged position passes the second row of \eqref{eq:tilt}, then
$b\le f_1$ and \eqref{eq:right} follows, giving item 1. Otherwise try the
$R_5$ hand (contacts $(-c,d,b)$) rotated via \eqref{eq:clock} to target
excess $eL_*U_0(c)$; if its $p$ row fails, rotate the original hand to
target $eL_*$ ($\Delta<g_0$) or $eL_*(b-f)/(a-f)$ ($\Delta\ge g_0$). Since
$|b+c-d|\ge2f-D(f)$, the turn is $\le11.2e$, with point and contact
drifts $<20e$ and $<31e$. Appendix~\ref{ap:finite} shows that coupling
the shared $q$ support point across both hands prevents simultaneous
slant failure and verifies all upper rows (in particular the transported
$N_p(b),L_p(c)$ velocities achieve $B_1$ and $<3.32$ on $IT$), yielding
item 1.

\smallskip
\noindent\emph{Step 3. Left starts ($b\le f$).}
If $W\subset N$, this is item 3. Otherwise work with $W'=SW$ and its
contacts $(b',c',d')=(-b,d,c)$, setting $H_y=n\cdot(y-\Up)$ and
$S_y=Jn\cdot(y-\Up)$. By the initial normal $m^\Gamma_0$ of $\Gamma$
($[n,m^\Gamma_0]/(n\cdot m^\Gamma_0)\in(.0642219,.0642220)>1/16$),
\begin{equation}\label{eq:corner}
 H_y\le0,\qquad S_y\le-16H_y\qquad(y\in K_a).
\end{equation}
Only \eqref{eq:tu}, \eqref{eq:fan}, \eqref{eq:gamma}, or \eqref{eq:VP}
can fail for $W$. Appendix~\ref{ap:finite} shows that a \eqref{eq:tu} or
\eqref{eq:fan} failure gives $H_y>-.58e$, $d'>.1274$, $b'\le b_0+30e<B_T$,
while a curved failure gives localization within radius
$R_e=(1.6e+1.5\zeta^2)/(\zeta-\zeta^3/6)+182e<.00112$ ($\zeta=.00036$),
forcing $b'\le b_\lambda+.00322$, $d'\ge d_\lambda-.000184$ on $\Gamma$
and $d'>D_0-10.3e$, $b'\le.1155+.00322$ on \eqref{eq:VP}. In every case
$d'>.1274$, $b'<f$, $h_W(Sq)>1/2$, so $W'$ passes the slants, lower
tests, $\Gamma$, and \eqref{eq:VP} with $c'\le D(d')<.1405$. If $W'$
passes all remaining rows, this is item 2.

Otherwise fix a point $x\in W'$ failing \eqref{eq:it}, \eqref{eq:tu}, or
\eqref{eq:fan}. By Appendix~\ref{ap:finite}, $c'\ge a+3.33e$,
$h_{W'}(Sq)>.52$ (hence $h_W(-q)<.48$), and whenever $b'\le B_T$,
\begin{equation}\label{eq:counter}
 H_x>-.58e,\qquad S_x<-.02\ell,\qquad
 H_x\le r_B(b'-b_0)+r_C(c'-c_0),
\end{equation}
where $n=\lambda_1(R-N_p(b_0))+\lambda_2(R-L_p(c_0))$ defines positive
$r_B=\lambda_1(R-N_p(b_0))\cdot j$ and $r_C=\lambda_2(R-L_p(c_0))\cdot k$.

If any $y\in W$ has $H_y\ge-.58e$, then $b'\le b_0+30e<B_T$, both $x,y$
have $u_{96^\circ}$-projection $>.540$, and \eqref{eq:affineU} gives
$g_W(\delta_u)\ge a_nH_x-a_JS_x>0$ (using $a_n<2.71429$, $a_J>.00060069$
and \eqref{eq:counter}). Since $Su_{96^\circ}=u_{24^\circ}$,
\eqref{eq:phase} forces $g_{W'}(\delta_u)\le0$, whence $S_y\ge-2700e$ and
(Appendix~\ref{ap:finite})
\begin{equation}\label{eq:endbox}
 (b'-b_0,\,c'-c_0,\,d'-d_0)\in
 e\big([-88500,30]\times[-6,3100]\times[-2800,10]\big).
\end{equation}
Otherwise the curved bounds give $d'\ge d_0-.000184$,
$c'\le c_0+.000196$, forcing $b'>.031$ via \eqref{eq:counter} if
$b'\le B_T$. In both cases $b'>.0265$, proving \eqref{eq:leftmarks}.

Now solve \eqref{eq:clock} for $W$ with clockwise turn $\le55e$ to target
excess $eL_*U_0(b')$. Outside \eqref{eq:endbox}, $b'+c'-d'\ge.031+a-D_0$
suffices; inside \eqref{eq:endbox}, keeping the last inequality of
\eqref{eq:counter} with $h_*=(1-D'(c_0))/r_C$ gives
$b'+c'-d'\ge b_0+c_0-d_0+(1-h_*r_B)(b'-b_0)-.58h_*e\ge b_0+c_0-d_0-(88500-6076)e$,
so at $55e$ the excess over target divided by $e$ exceeds $.003038$ after
deducting $1.5Q_Le$ ($Q_L=55^2/2$; \cm{R2}, \file{ledger.py}).

\smallskip
\noindent\emph{Step 4. Checking the moved position $gW$.}
By \eqref{eq:lip} and \eqref{eq:point}, points move by $<96e$ and support
points by $<152e$. The first row of \eqref{eq:tilt} uses
$(\alpha-L_*)U_0(f)>e\{152/(H_0+a)+1/(2(H_0+a)^2)\}$.
The $-q$ row follows from the $.48$ bound, and the contact drifts
give $b_{\rm out}\le f$ and $d_{\rm out}\ge-s(0)$. For the $p$ row
write $\theta>0$ for the clockwise angle. The inverse normal
$\rot(\theta)p$ is in the cone of $p,u$. Their lines of height $1/2$
meet at $Z$, hence $h_{gW}(p)\le p\cdot gZ$. This is below $1/2$,
since $p\cdot(JZ+\Theta(c',d'))>.01$ and the displacement error is at
most $\theta^2$ by the two strip equations. As $|gX|<.58$ for $X\in W$,
width one gives $0\in\intt(gW)$. Now \eqref{eq:common} applies.
For $0\le l\le24.01$,
\eqref{eq:point} and \eqref{eq:corner} give
\begin{equation}\label{eq:Umove}
 H_{gy}+elS_{gy}\le(1-16\cdot82e)H_y-eA_U+eE_U,\qquad
 A_U=.9992U_0(b')\frac{n\cdot(J\Up+\Theta(c',d'))}{b'+c'-d'},
\end{equation}
with $E_U=(2Q_L+24.01\cdot96)e$. Since $n\cdot(J\Up+\Theta(c',d'))>.005$,
$A_U>E_U$, giving $H_{gy}\le0$; at $T-N_p(B_T)$, the disk margin
$(B_T+.0265)(T-N_p(B_T))\cdot j>96e$ finishes \eqref{eq:it}.

On $\Gamma$, write $A(C,D)=m^\Gamma_\lambda\cdot(JY_\lambda+\Theta(C,D))$.
Let $m=m^\Gamma_\lambda$, let $m'$ be the inverse-rotated normal, and
let $t_0$ be the restoring translation. Apply \eqref{eq:point} at
$Y_\lambda$ and use the local quadratic support estimate of
Appendix~\ref{ap:finite}. Absorbing the $|k_\nu|$ error by
$.0006U_0(f)>1.5Q_Le$ gives
\[
 h_{K_a}(m')+m^\Gamma_\lambda\cdot t_0
 \le h_{K_a}(m^\Gamma_\lambda)-e\frac{.9992U_0(b')A(c',d')}{b'+c'-d'}+3.5Q_Le^2 .
\]
The right side is below $h_{K_a}(m)$. Indeed $A(c',d')\ge A(a,D_0)>.01$
and $b'+c'-d'<.26$. If a strengthened row fails, take the actual
support point $y=x_W(m')$. Its deficit in $K_a$ at $m'$ is less than
$1.6e$. Since the normal turns at rate $>.0065$ and $.003(.0065)>55e$,
$m'=m^\Gamma_{\lambda'}$ on the old arc.

Localize this point anew, even in the case of \eqref{eq:endbox}.
Appendix~\ref{ap:finite} gives $|Y_\lambda-y|<R_e$, hence
\[
 m\cdot(Y_\lambda-y)\le(1.6+55R_e)e .
\]
Projecting the disks at $N_p(-b'),L_p(d')$ onto the corresponding
radii at $Y_\lambda$ gives $b'\le b_\lambda+R_e/.35$ and
\[
 d'\ge d_\lambda-\frac{(1.6+55R_e)e+.008R_e}{.05}>d_0-.000184 .
\]
Here the second radius has $k$ component $>.05$ and absolute
tangential component $<.008$ relative to $m$. Thus
$c'\le D(d')<c_0+.000196$. Put $b_+=b_\lambda+.00322$,
$c_+=c_0+.000196$, $d_-=d_0-.000184$. Monotonicity of $A$ yields
\[
 \frac{.9992U_0(b')A(c',d')}{(b'+c'-d')M_\lambda}
 \ge\frac{.9992U_0(b_+)A(a,D_0)}{(b_++c_+-d_-)M_\lambda}>.82394 .
\]
As $.2823<M_\lambda<1.352$ (2048 intervals, Appendix~\ref{s:cert}),
$.0027M_\lambda>3.5Q_Le$ pays for the quadratic error.

To recover the additional $.073e$ use the same $y$ and the fixed
failure point $x\in W'$. Repeat the decomposition defining $r_B,r_C$
at $z_{\lambda'}$, writing $(b_s,c_s,d_s)$ for its parameters. We
have $r_C>.12$ and $r_B\ge0$. Indeed $z_{\lambda'}-L_p(c_s)$ and
$n$ are unit vectors with positive $k$ components, and
$w\cdot(z_{\lambda'}-T)\ge0$. The former vector therefore turns
from $n$ towards $w$, giving the nonnegative first coefficient.
Put $P^-=Y_{\lambda'}-N_p(-b_s)$ and $Q^-=Y_{\lambda'}-L_p(d_s)$.
Disk projection and concavity of $D$ give
\begin{align*}
 P^-\cdot(y-Y_{\lambda'})&\le-(b'-b_s)P^-\cdot j,\\
 Q^-\cdot(y-Y_{\lambda'})&\le D'(c_s)(c'-c_s)Q^-\cdot k .
\end{align*}
Consequently
\[
 E=-\frac{r_BP^-}{P^-\cdot j}+\frac{r_CQ^-}{D'(c_s)Q^-\cdot k},
 \qquad E\cdot(y-Y_{\lambda'})\ge r_B(b'-b_s)+r_C(c'-c_s)\ge H_x .
\]
The last bound uses the two disks of $W'$ at $x$. Differentiating the
circle equations gives
$E\cdot\dot Y_{\lambda'}=r_B\dot b_{\lambda'}+r_C\dot c_{\lambda'}
=n\cdot\dot z_{\lambda'}=0$.
Thus $E$ is inward normal, with $E\cdot m'<0$ and $1/|E|>.366$.
Appendix~\ref{ap:finite} gives $r_B(b'-b_s)+r_C(c'-c_s)>.20e$.
The original deficit at $m'$ therefore exceeds $.366(.20)e>.073e$,
contradicting the failure after translation and rotation.

If \eqref{eq:tu} or \eqref{eq:fan} still fails, \eqref{eq:Umove} gives
$H_y\ge-.58e$ at its preimage, putting us in \eqref{eq:endbox} with
$A_U>.26997$. If $g_{W'}(\delta_u)<-.82e$, then
$H_y\le-.82e/2.724$ (Appendix~\ref{ap:finite}), contradicting
$\cos\phi((1-16\cdot82e).82/2.724+.26997-E_U)>.57$,
where $\phi$ is the angle from $n$ to the tested normal. Otherwise
$-.82e\le g_{W'}(\delta_u)\le0$, and restoring the $u,w$ supports of
$F_3\rot(-\delta_u)W'$ yields the auxiliary position of item 2 with
$.05252<b_{\rm aux}<f$, $c_{\rm aux}<a$, $d_{\rm aux}>0$
(Appendix~\ref{ap:finite}; \cm{R2}, \file{ledger.py}).

Finally, applying \eqref{eq:point} to $L_p(d')$ proves \eqref{eq:leftmotion}
via $.0006U_0(f)>1.5Q_Le$ (margin in $(1.9,2.1)\cdot10^{-17}$) and
$.024(.007)>Q_Le$; Lemma~\ref{lem:twodisk} then yields \eqref{eq:VP},
completing item 4.
\end{proof}

\begin{lemma}\label{lem:twodisk}
The moving position of Lemma~\ref{lem:selector}, item 4, satisfies
\eqref{eq:VP} and \eqref{eq:cut} with $s=\eta$.
\end{lemma}
\begin{proof}
Extend $\beta_0$ by zero and write $m=m_t$, $\mu=\mu_t$, $z=z(t)$,
$Y=Y_t^p$, $p_*=P_e(z)+\eta\beta_0(t)$. On $z_l\le z\le z_h$, we have
$.009<\mu<.054$ (endpoint slopes in $(.0091269,.0091270)$ and
$(.0530027,.0530029)$), $0<p_*<10.3$, $\mu p_*<.6$, and
$P_t=Y-N_p(-z)$ satisfies $|P_t|=1$, $P_t\cdot j=\sqrt{1-A_t^2}>.35$
($A_t=1/2+v\cdot Y$), with
$z'(t)=\mathcal R_t^{-3}(\half+rt-A_t(r-t/2)/\sqrt{1-A_t^2})<0$.

Suppose $Z_1\in gW$ fails a row. Put $s_*=1-m\cdot(Z_1-C_L)\ge0$, so
$s_*+m\cdot(G-C_L)<e\mu p_*$. By concavity ($D'(a)<-11/12$),
$d'-D_0\le3.33D'(a)e<0$, while \eqref{eq:leftmotion} gives $D_0-d'<11e$
and $c'-a<12e$. Hence $R_k$'s denominator is $\le b'+\Delta_e$ and its
numerator is $\ge1/2+(a-D_0/2)/r$, yielding
\begin{equation}\label{eq:samedisk}
 \frac{s_*}{e\mu}+F_e(b')<F_e(z)-\gamma_e+\eta\beta_0(t).
\end{equation}
From the second disk at the same point, $P_t\cdot(Z_1-C_N)\le1$; using
$|Z_1-C_L-m|\le\sqrt{2s_*}$, $|G-C_L|<107e$, and $|C_N-N_p(-b')|<96e$
gives $(b'-z)_+\le(203e+\sqrt{2s_*})/.35$. Convexity of the decreasing
function $F_e$ implies $F_e(b')\ge F_e(z)-d_e(z)(b'-z)_+$, and completing
the square in $\sqrt{2s_*}$ bounds the left side of \eqref{eq:samedisk}
below by $F_e(z)-E_e(z)$, forcing $\gamma_e-E_e(z)<\eta\beta_0(t)$.
Off $I_p$ this contradicts the definition of $\gamma_e$ (as $\mu,d_e$
decrease). On $I_p$ use 18 closed panels of width $.001$ (\cm{W03}).
Since $z'<0$ and $\mu_t'=\mathcal R_t^{-3}>0$, $E_e(z(t))$ attains
its maximum at each right endpoint. Bound $\beta_0$ separately by its
larger endpoint value on each panel. This covers the two joins and both
zero endpoints, and gives $\gamma_e-E_e(z(t))-\eta\beta_0(t)>
.00942,.00830,.00774$ on $[.016,.020]$, $[.020,.030]$, $[.030,.034]$
respectively, a contradiction.
\end{proof}

\section{One rotation for all the remaining inequalities}\label{s:turn}
Take a successful output $W\subset N$ of Lemma~\ref{lem:selector} with
actual contacts $(b,c,d)$ and excess $\sigma\ge0$ (so $c\le D_0$ from the
$G$ row). If $W$ fails \eqref{eq:cut} at $s=\eta$, pick a strict
violation $X,t$. Then
$1-m_t\cdot(X-L_p(c))+\mu_t(D_0-c)<e\mu_tp_*$, whence $c>D_0-10.3e$,
$|X-Y_t^p|<\sqrt{1.2e}+10.3e<.00037$, and $d<a+12e$ (by $c\le D(d)$ and
$D'(a)<-11/12$). Projecting the $-v$ disk onto $P_t$ (with
$P_t\cdot v>0$) yields $(-b-z)P_t\cdot j+\sigma P_t\cdot v\le P_t\cdot(Y_t^p-X)$,
forcing
\begin{equation}\label{eq:filter}
 D_0-10.3e<c\le D_0,\qquad d<a+12e,\qquad -b<.117 .
\end{equation}
This rules out items 1 and 2, and Lemma~\ref{lem:twodisk} rules out
item 4, leaving
\begin{equation}\label{eq:regular}
 W\subset K_a\cap N,\qquad \sigma=0 .
\end{equation}

\begin{proposition}\label{p:replacement}
Every constant-width-one position satisfying \eqref{eq:regular} fits in
$C_\eta$ either unchanged, reflected across the $v$-axis, or rotated
clockwise by $10^{-9}$ radians with the $u,w$ supports restored.
\end{proposition}
\begin{proof}
Assume \eqref{eq:filter} with failure witness $X,t$, and write $b'=-b$.

\smallskip
\noindent\emph{Step 1. Reflection $SW$.}
$SW$ has contacts $(b',d,c)$ and $\sigma=0$. Since $c>a$, $(-p)\cdot M(c)>1/2$
gives the $p$ row. With $A^-=Sq$, direct evaluation ($A^-\cdot G>-.351$,
$(A^-)_x\in(.032,.033)$, $(A^-)_y>.999$, $(m_t)_x>-.487$, $(m_t)_y>.873$)
gives $q\cdot SX>1/2$ and hence the $-q$ row; circumradius $<1$ gives
$0\in\intt(SW)$, proving \eqref{eq:common} and the lower tilt. On the
charged arc, $L_p(d)$ leaves $\mu(D_0-d)>.007(.017)$. On $\Gamma$,
$m_V=\Vp-G$ has $\mu_V=m_V\cdot k\in(.0529,.0532)$ and every $\Gamma$
normal $\nu$ satisfies $\mu_V\le\nu\cdot k<.076$, $\nu\cdot w>.996$,
$|\nu-m_V|<.024$ (using \eqref{eq:corner} with $n\cdot k<.1373$,
$n\cdot w>.990$ at the $\Up$ end), leaving margin
$\ge.0529(.017)-.024^2/2>1.6e$ throughout. Indeed compare the disk
centred at $L_p(d)$ with the old point $\Vp=G+m_V$ and use
$\nu\cdot m_V-1=-|\nu-m_V|^2/2$.

Thus if $SW$ fails, some $x'\in SW$ and unit normal $\nu$ of
\eqref{eq:it}, \eqref{eq:tu}, or \eqref{eq:fan} satisfy
\begin{equation}\label{eq:reverse}
 \nu\cdot(x'-Q)>1+.43e,\quad .13<\nu\cdot k<.16,\quad
 -.377<\nu_x<-.358,\quad \nu_y>.926 .
\end{equation}
For $IT$ and the fan use $3.34(\nu\cdot k)>.43$. For the tilted
line its normalized height above $Q$ is
$(1+.46e)/\sqrt{1+\rho^2}>1+.43e$. These bounds include the common
normal and the tie of the two fan entries.
The $L_p(d)$ disk forces $a+2e<d<a+12e$ and
$|x'-(Q+\nu)|<12e+\sqrt{24e}<.002$. Since $A^-\cdot Q>-.359$, this gives
$A^-\cdot x'>.52$, so $h_W(-q)<.48$. Moreover $j\cdot(Q+\nu)>.27$, so
$b'\le.03$ would give $|Q+\nu-N_p(b')|>1.007$, contradicting
$|x'-N_p(b')|\le1$. Hence in the original position,
\begin{equation}\label{eq:good}
 .03<b'<.117,\quad a+2e<d<a+12e,\quad
 D_0-10.3e<c\le D_0,\quad h_W(-q)<.48 .
\end{equation}

\smallskip
\noindent\emph{Step 2. Clockwise turn $\theta=10^{-9}$.}
Let $gX=\rot(-\theta)X+t_0$ restore the $u,w$ supports, and put
$V_X=JX+\Theta(d,c)$. By Section~\ref{ss:mov},
$|t_0+\sin\theta\,\Theta(d,c)|\le1-\cos\theta$, so for $|X|\le1/\sqrt3$,
\begin{equation}\label{eq:turn}
 |gX-X+\sin\theta\,V_X|\le\theta^2,\qquad |gX-X|<2\theta ,
\end{equation}
and contacts drift by $<3\theta$. Since $.012<b'+d-c<.12$,
\eqref{eq:clock} gives $0<\sigma_g<\theta$, $-.118<b_g<0$, $d_g>a$; then
$h_{gW}(-v-\tau j)\le1/2+\sigma_g-\tau b_g+\tau^2/2<1/2+\tau H_0$
(as $2.5\cdot10^{-7}<\tau<2.7\cdot10^{-7}$), \eqref{eq:good} keeps $-q$,
and the inverse normal $\rot(\theta)p$ lies in the cone of $p,u$.
Thus $h_{gW}(p)\le p\cdot gZ<1/2$ by \eqref{eq:turn} at the intersection
$Z$ and $p\cdot V_Z>.02$. Again $|gX|<.58$ gives $0\in\intt(gW)$, proving
\eqref{eq:common}.

For any remaining upper row, a violation at $gX$ implies
$\nu\cdot X>h_{K_a}(\nu)-2e$ by \eqref{eq:turn}, and we test the inward
speed
\begin{equation}\label{eq:velocity}
 \nu\cdot V_X=\nu_w(X_k-c)+\nu_k\big((d-c/2)/r-X_w\big)
\end{equation}
($X_k=k\cdot X$, $X_w=w\cdot X$).
\begin{itemize}
\item \emph{Charged arc:} $|X-Y_t^p|\le\sqrt{4e}+10.3e<.001$, so
$X_k-c>\mu_t-.001$, $X_w\le1/2$, $d-c/2>0$, giving
$m_t\cdot V_X>.996(\mu_t-.001)-\mu_t/2>.003$; the decrease
$>.003\sin\theta-\theta^2>2\cdot10^{-12}$ beats the extra cut
$.034e\eta<4\cdot10^{-13}$.
\item \emph{Arc $\Gamma$:} With $t_V=\mu_V/(m_V\cdot w)$,
$s=\nu_k/\nu_w\ge t_V$, $s_-=t_V-.001$, combining
$(w+sk)\cdot(X-\Vp)>-2e/.996$ with the original circular row
$(w+s_-k)\cdot(X-\Vp)\le\mathcal R_{s_-}-\mathcal R_{t_V}-(s_--t_V)\mathcal R'_{t_V}\le5\cdot10^{-7}$
yields $X_k>D_0+\mu_V-.001$, hence
$\nu\cdot V_X>.996(.0529-.001)-.076/2>.013$, contradicting $X\in N$.
\item \emph{Rows \eqref{eq:it}--\eqref{eq:fan}:} \eqref{eq:it} allows
$>.43e>2\theta$ beyond $K_a$. For \eqref{eq:tu}--\eqref{eq:fan},
$|\nu-n|<25e$ and normalized height $\ge-.57e$ above $\Up$ would force
$H_X>-32e$, $S_X<512e$ by \eqref{eq:corner}, whence
$\nu\cdot V_X\ge n\cdot V_{\Up}-S_X-25e>.007$ (as $n\cdot V_{\Up}>.008$,
$|V_X|<1$), strictly decreasing the projection.
\end{itemize}
Thus $gW\subset C_\eta$.
\end{proof}

By completion and nesting,
\begin{equation}\label{eq:upper}
 C_s\in\UU\quad(0\le s\le\eta),\qquad C\le|C_\eta|.
\end{equation}

\section{Two ordinary area estimates}\label{s:area}
\subsection{Radial comparison between \texorpdfstring{$N$}{N} and \texorpdfstring{$K_a$}{Ka}}
At $a=\cc$, every new supporting line of $N$ cuts into $K_a$ by at most
$1.6e$ (checking \eqref{eq:tilt}--\eqref{eq:VP}: $\le.99e+(e\kappa)^2/2$
on the upper tilt, $0$ on the lower tilt, $\le.57e$ on
\eqref{eq:tu}--\eqref{eq:fan}) and has origin intercept $>.499$, whence
\begin{equation}\label{eq:contract}
 (1-4e)K_a\subset N .
\end{equation}
On $K_a$, $|X|<.578$ and $h_{K_a}\ge1/2$. At a regular point
$X\in\partial K_a$ with outward unit normal $m$, $h=m\cdot X$, and radial
endpoint $\lambda X\in\partial N$, any single inequality
$(m+etJm)\cdot Z_0\le h+eb$ ($w_X=b-tJm\cdot X$) gives
$\lambda\le1+ew_X/(h+etJm\cdot X)$. For the choices below $|tw_X|\le160$, $|w_X|\le1.6$,
and $h+etJm\cdot X>.499$. Since $\operatorname{perim}(K_a)\le2\sqrt3$, the
polar area formula yields
\[
 |N|-|K_a|=\int_{\partial K_a}\frac{h}{2}(\lambda^2-1)\dd s
 \le e\int_{\partial K_a}w_X\dd s+700e^2 .
\]
Indeed $|X|^2\dd\arg X=h\dd s$. Squaring the positive radial bound,
the integrated error divided by $e^2$ is at most
$2\sqrt3(160\cdot.578/.499+.578\cdot1.6^2/(2\cdot.499^2))<700$.
This signed estimate allows expansion along some rays.
Choose the first row of \eqref{eq:tilt} on $-v$, the second on
$j\cdot X\in[f_1,a]$ along $+v$, the second branch of \eqref{eq:right}
for $t\ge.000020$ (with $Z_r=N_p(a)+\sqrt{1-.000020^2}\,v+.000020j$),
\eqref{eq:it} on $IT$, \eqref{eq:tu} on $T\Up$ (endpoint $w_X$ values
$.46,-.57$), \eqref{eq:gamma} on $\Gamma$, \eqref{eq:VP} on the charged
arc, and unchanged rows elsewhere. Integrating
$\int m\dd s=-J(X_{\rm end}-X_{\rm start})$ gives
\begin{equation}\label{eq:gain}
\begin{aligned}
 \frac{|K_a|-|N|}{e}\ge{}&
 [V_0v+B_1j,I-Z_r]+\frac{\kappa(a-f_1)^2}{2}+.055\ell+J_\Gamma+J_p\\
 &{}-3.34[k,T-I]-\frac{\alpha(H_0+a)}2-700e ,
\end{aligned}
\end{equation}
where
\begin{align*}
 J_\Gamma&=\int_{.003}^{.997}(.81M_\lambda+.073)|Y'_\lambda|\dd\lambda>.00968727520,\\
 J_p&\ge\int_{.009127}^{.052928}\frac{xP_e(-\beta(G+xk+\sqrt{1-x^2}\,w))}{\sqrt{1-x^2}}\dd x
 >.01034088982114 .
\end{align*}
Here $J_p$'s integrand increases (by $z'<0$ and monotonicity of $P_e$),
so a 1024-panel left Riemann sum suffices. For $J_\Gamma$, cancelling
$|Y'_\lambda|$ yields
$f_\Gamma(\lambda)=.81U_0(b_\lambda)[JY_\lambda+\Theta(c_\lambda,d_\lambda),Y'_\lambda]/(b_\lambda+c_\lambda-d_\lambda)+.073|Y'_\lambda|$;
midpoint degree-3 interval Taylor quadrature on 128 equal panels encloses
$J_\Gamma\in(.00978496,.00978503)$. Substituting into \eqref{eq:gain}
gives $(|K_a|-|N|)/e>.00649870356013$, and with $A(\cc)<L+4\cdot10^{-32}$
(Lemma~\ref{lem:stationary}),
\begin{equation}\label{eq:N}
 |N|<.844080984732629 .
\end{equation}

\subsection{Exposure and exact area loss on \texorpdfstring{$I_p$}{Ip}}
Set $\phi(t)=tP_e(z(t))$, $h(t)=\mathcal R_t-e\phi(t)$ ($=H_{\rm vp}(t)$
on the charged interval), and $h_s(t)=h(t)-esF_0(t)$ for $0\le s\le\eta$,
corresponding directly to $C_s$. Using 480 and 180 closed panels of width
$10^{-4}$ (\cm{W02}, via interval Taylor triples $(g,g',g''/2)$),
\begin{equation}\label{eq:panels}
\begin{array}{ccl}
 {[.007,.055]}&480&0<\phi<1,\quad0<\phi'<30,\quad .99<h''<1.01,\\
 {[.016,.034]}&180&.9979<h''<1 .
\end{array}
\end{equation}
An independent check via explicit differentiation of
$A_t=1/2+v\cdot Y_t^p$, $B_t=j\cdot Y_t^p$, $c_t=\sqrt{1-A_t^2}$,
$z'=-A_tA'_t/c_t-B'_t$,
$z''=-A_t A''_t/c_t-(A'_t)^2/c_t^3-B''_t$, and
\[
 h''=\mathcal R_t^{-3}-ed_e(z)[-2z'+t(2(z')^2/(z+\Delta_e)-z'')]
\]
gives
$.99527<h''<.99992$ and $.99823<h''<.99961$ respectively. Since
$\beta_0$ is $C^1$ and piecewise polynomial with $|\beta_0'|\le375$,
$|\beta_0''|\le375000$, we get $|F_0'|<14$, $|F_0''|\le13500$, and
$h_s''>.9978$ on smooth pieces of $I_p$, so $h_s$ is strictly convex on
the entire charged interval.

\begin{lemma}\label{lem:expose}
For each $t\in I_p$ and $0\le s\le\eta$,
$Z_s(t)=G+h_s'(t)k+(h_s(t)-th_s'(t))w$ is the unique support point of
$C_s$ with normal $m_t$.
\end{lemma}
\begin{proof}
Strict convexity of $h_s$ gives all charged inequalities with equality at
$t$. Every unit normal within $.006$ radians of $m_t$ lies strictly
inside the charged arc (margins $\ge(.016-.00913)/(1+.055^2)$ and
$(.0529-.034)/(1+.055^2)$), and every tilted or added normal outside the
circular family stays within $.001$ radians of its old normal (by
\eqref{eq:constants} and $\ell>.05116$), settling all rows within $.005$
radians. For any remaining unit normal $\nu$ at
angle $\theta\in[.005,\pi]$ from $m_t$, the points $Y_\pm$ on the old
arc at angles $\pm d$ ($d=.005$) satisfy
$\max_\pm\nu\cdot(Y_\pm-Y_t^p)=\cos(\theta-d)-\cos\theta\ge1-\cos d>.00001249$.
By \eqref{eq:contract}, $(1-4e)Y_\pm\in N$ at projection cost
$\le4e(.578)$, while
$|Z_s(t)-Y_t^p|\le e(30+1+.034\cdot30)+e\eta(14+.034+.034\cdot14)$,
leaving margin $>8\cdot10^{-6}>.034e\eta$ against every normalized row of
$C_s$. Adjacent charged lines force uniqueness at equality.
\end{proof}

In the coordinates of \eqref{eq:slope}, $x_s(t)=h_s'(t)$ increases
strictly on $I_p$ with fixed endpoints, since $F_0=F_0'=0$ at
$.016,.034$. For $x$ outside this common range the derivative
$h_s'(t)-x$ has constant sign, so the minimum of $h_s(t)-tx$ occurs
at a fixed endpoint and is independent of $s$. Inside the range the
exposed point of Lemma~\ref{lem:expose} makes each section nonempty
and realizes its upper endpoint
$y_s(x)=\min_{t\in I_p}\{h_s(t)-tx\}$. The lower endpoint stays fixed
because all changed rows are upper bounds. The unique minimizer
$t_s(x)$ is continuous. Comparing the two minima at $s$ and $s+\delta$
using each other's minimizers gives
$\partial_sy_s(x)=-eF_0(t_s(x))$. Integrating in $x=h_s'(t)$ and then
in $s\in[0,\eta]$, we integrate by parts on the smooth pieces. The
terms at the joins cancel by continuity of $F_0,F_0'$, giving
\begin{equation}\label{eq:loss}
 |N|-|C_\eta|=e\eta\int_{I_p}F_0(t)h''(t)\dd t
 +\frac{(e\eta)^2}{2}\int_{I_p}F_0'(t)^2\dd t .
\end{equation}
By symmetry around $.025$, $\int_{I_p}F_0=.025(.010+.004)=.00035$, and
$\int_{I_p}(F_0')^2\le.018\cdot14^2$; with \eqref{eq:panels},
\begin{equation}\label{eq:strictloss}
 3.785\cdot10^{-15}<|N|-|C_\eta|<3.794\cdot10^{-15}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Proposition~\ref{p:lower} gives $C_H\ge\Astar>L$. By \eqref{eq:upper},
\eqref{eq:N}, and \eqref{eq:strictloss},
$C\le|C_\eta|<.844080984732629-3.785\cdot10^{-15}=U$, and subtracting
gives \eqref{eq:gap}.
\end{proof}

\appendix

\section{The two changes of sign}\label{ap:switch}
Here we verify the area exclusions of Proposition~\ref{p:switch} for the
fixed receiver $K\in\UU_H$ of Section~\ref{s:switch}. Writing $c_O$ for
the arc term in \eqref{eq:prices}, a triple of upper bounds
$(\delta_{\mathsf A},\delta_{\mathsf C},\delta_{\mathsf E})$ on the three
sector deficits gives $|K|\ge r-\delta_{\mathsf A}-\delta_{\mathsf C}-\delta_{\mathsf E}$.

\subsection{Deficit rules and angular interpolation}
Reflect $\mathsf E$ into $\mathsf C$ by $F_3$ when using lower-corner
coordinates. Put $A_0=(0,2H_0)$, $C^\circ=(1/2,-H_0)$,
$D_*^o=H_0/2-\pi/24$, $D_{\rm disk}(b,x)=D_*^o-Q_d(b)-Q_d(x)$, and
\[
 \Delta(b,x;P_1,\ldots,P_n)
 =\half[L_p(b),C^\circ]+\half[C^\circ,Z(x)]-\sum_{i=0}^{n}\half[P_i,P_{i+1}],
\]
with $P_0=L_p(b)$, $P_{n+1}=Z(x)$, replacing $\half[\,\cdot\,,\,\cdot\,]$
by $c_O$ on any marked unit arc (zero chords omitted). Write
$\mathcal B(b;P_1,\ldots,P_n\mid M(z))$ when $x=-z$ and the last edge is
a unit arc about $M(z)$.

Two tangents from a side point at coordinate $b$ to the half-unit disk
gain $Q_d(b)$ (disjoint interiors whenever
$\arctan(2b)+\arctan(2x)\le\pi/6$, justifying $D_{\rm disk}$); extending
a tangent of a unit arc by length $t$ gains $J_d(t)$. In particular, if
the last arc is about $M(z)$ ($z>0$, starting normal preceding
$u_{-2\arctan(z+\max(z,x))}$) and $Z(x)\in K$, then $\mathcal B$ is
reduced by $J_z(x):=3Q_d(z)+Q_d(x)$ for $0\le x\le z$ and $J_d(z+x)$ for
$x\ge z$ (via the tangent chord through $u_{-2\arctan(2z)}/2$ for $x=z$,
or following the disk to $u_{-2\arctan(2x)}/2$ for $x<z$); for
$z\le x\le2z$, $J_z^0(x):=3Q_d(z)+Q_d(x)\le J_d(z+x)$ still applies since
$J_d'(z+x)\ge Q_d'(x)$. Polar and normal orders are certified by
determinants and positive dot products.

For every mesh direction $n$, $h_W(n)$ is bounded above by the minimum of
$1+n\cdot X$ over cycle vertices and $n\cdot X$ at vertices whose normal
cone contains $n$. Between adjacent mesh directions separated by
$\gamma<\pi$, the coefficients expressing an intermediate normal are
$\sin(\gamma-\theta)/\sin\gamma,\sin\theta/\sin\gamma$. Their sum is at
most $\sec(\gamma/2)$. Apply sublinearity to the sum of the three
supports before subtracting $3/2$. For the small five-cycle this
upper estimate is applied to the three opposite supports.

\subsection{The first interval}
Write $T_0(x,y)=r(H_0-x)(H_0-y)/2$. The contact triple $(-d,b,c)$ is
cyclically permuted and negated by $R_1$, with its last two entries
swapped by $F_3$. Two positive peaks at distinct corners leave deficits
$\le.002516$ twice and $\le r(H_0-.088)(2H_0-1/2)$ in the third sector.
At $.17$, taking chords in $\mathsf E$ through $F$,
$-u_{2\arctan(i/40)}/2$ ($0\le i\le7$), $-q/2$, $N_p(.17)$, $D^\circ$
(and reflecting by $F_3$ for $\mathsf C$) gives $|K|>.84470984$. For
opposite peaks the deficits are $\delta_{\rm sym}(t)$ and twice
$T_0(t,D(t))$; when $t\le P$, \eqref{eq:asym} at $(.05,P)$ reduces one
lower deficit by $r(P-t)(H_0-D(t))/2$ except for $R_3,R_4,F_0,F_5$, where
the new triangle between the rays through $M(-D(t)),N_p(t)$ gives the
fourth entry of the first table in Section~\ref{s:switch} (32 panels on
each side of $P$, degree-19 arctangent truncation).

\subsection{The small interval}
Fix $0\le a\le.064$ and $d=D(a)$. For $0<\tan(\theta/2)\le.025$ the
initial scores are $(\cos\theta-1)/2+(d-2a)\sin\theta$ and
$(\cos\theta-1)/2-(2s-t)\sin\theta$ for the five- and seven-cycles.
Here $d-2a>.02$ and $2s\ge t$, giving opposite strict signs. On the
remaining half-angle mesh $.025+.245i/24$ ($0\le i\le24$), the bounds
on $-g_W,g_V$ are below $-.00015$. The angular gaps are below $1/48$,
so interpolation preserves both signs. Symmetry supplies the other
half of the interval.
Put $G_d=L_p(d)$, $P_l^d=G_d+w$, and
\begin{align*}
 \delta_{\mathsf A}(a)&=\half[P_r,A_0]+\half[A_0,P_l^d]-c_{N_p(a)}(P_r,I)-\half[I,P_l^d],\\
 C_5(a,x)&=\mathcal B(d;G_d\mid M(a))-J_d(x+a),\qquad
 H(a,x)=r-\delta_{\mathsf A}(a)-C_5(a,x)-D_*^o .
\end{align*}
An opposite pair has lower deficits $\le C_5(a,a)$, giving
$r-\delta_{\rm sym}(a)-2C_5(a,a)>.84591$. For an adjacent pair
$W(a),R_5W(a)\subset K$, the reflected arc about $M(a)$ from $G_d$ to
$Z(-a)$ and the upper arc $P_rI$ establish $H(a,x)$ whenever $Z(x)\in K$,
with an extra bonus $J_d(Y-a)$ whenever $N_p(Y)+v\in K$
($a\le Y\le.124$).

For $V(s,t)$, set $F_s=-f_s$, $P_{s,t}=F_3T(s,t)$, $P'_{s,t}=R_2T(s,t)$,
$\gamma_d(X)=Q_d(\sqrt{|X|^2-1/4})$, $D_R(s)=\gamma_d(F_s)$,
$D_T(s,t)=\gamma_d(P_{s,t})$, and
$J(b,s)=\half[L_p(b),F_s]-\pi/48+b/4+D_R(s)/2$ (the rail to $L_p(b)$,
chord to $F_s$, and far half of the disk-tangent gain). Applying $R_i$ to
$V(s,t)$ yields:
\begin{center}\small
\begin{tabular}{@{}c|l@{}}\toprule
$i$ & Consequence in fixed sectors (using $R_4F_5=F_3$)\\\midrule
$0,2$ & $\mathsf E$ contains $P_{s,t}$ or $P'_{s,t}$ (after reflection), gain $D_T(s,t)$\\
$1$ & $\mathsf E$ contains reflected $F_s$, gain $D_R(s)$ (or $J(b,s)$ if $\max(x,y)\ge b$)\\
$3$ & $y\ge t$, and $\mathsf C$ has $F_s$ plus arc about $M(s)$ to $Z(-s)$\\
$4$ & $x,y\ge s$, and $\mathsf C$ has $P_{s,t}$ plus arc about $M(-s)$ to $Z(s)$\\
$5$ & $x\ge t$\\\bottomrule
\end{tabular}
\end{center}
Put $(s_1,t_1)=(.05475,.1095)$, $(s_2,t_2)=(.084,.124)$, $x_0=.106$.
Image 4 of either test alone gives
$r-\delta_{\mathsf A}(a)-\mathcal B(d;P_{s_i,t_i}\mid M(-s_i))-D_*^o+Q_d(s_i)+Q_d(\max(a,s_i))>.844127$.
Since $\delta_{\mathsf A}'(a)+(C_5)_a>.00212$ (even with $J_d(Y-a)$
included), $H(a,x)$ increases in $x$ and decreases in $a$; write
$H_x=H(.064,x)$. If $x\ge t_2$, $H_{t_2}+Q_d(t_2)>.844146$. For
$x_0\le x<t_2$ (excluding second image 5), all pairs $(i_1,i_2)$ are
covered by:
\begin{center}\small
\begin{tabular}{@{}llr@{\qquad}llr@{}}\toprule
Pair & Lower bound & $>$ & Pair & Lower bound & $>$\\\midrule
$0,2$ in test $i$ & $H_{x_0}+D_T(s_i,t_i)$ & $.844111$ &
$(3,1)$ & $H_{x_0}+J_d(t_1-.064)+J(t_1,s_2)$ & $.844110$\\
$(1,-)$ & $H_{x_0}+J(x_0,s_1)$ & $.845305$ &
$(-,3)$ & $H_{x_0}+Q_d(x_0)+Q_d(t_2)$ & $.844360$\\
$(5,1)$ & $H_{t_1}+J(t_1,s_2)$ & $.844179$ & & &\\\bottomrule
\end{tabular}
\end{center}
For $x<x_0$, test $V(t/2,t)$ as $t\downarrow x$ (ruling out image 5) with
$s=x/2$: images 1 and $0,2$ give $H_x+J(x,s)>.84432$ and
$H_x+D_T(s,x)>.84442$, while images 3 and 4 both force $\mathsf C$'s
deficit $\le C_3(a,x):=\mathcal B(d;F_s\mid M(s))-J_d(x+s)$ (for image 4,
$C_3(a,x)-\mathcal B(d;P_{s,x}\mid M(-s))$ is affine in $d$, vanishes at
$x=0$, has derivative $>.0089$ on the first 3 of 56 equal intervals and
value $>.0002$ on the rest). Since
$\delta_{\mathsf A}'(a)+\half D'(a)[k,G_d-F_s]+J_d'(.124-a)<-.00017$,
evaluating $C_5$ for $a\le s$ and $C_3$ for $a\ge s$ gives the common
base $H_{\min}=r-\delta_{\mathsf A}(s)-\max(C_5(s,x),C_3(s,x))-D_*^o$.
The two fixed tests have no image 4 or 5: adding
$\min(D_T(s_1,t_1),D_R(s_1),D_T(s_2,t_2))$ gives $>.844186$; second image
3 adds $J_d(t_2-s)+Q_d(x)+Q_d(t_2)$ ($>.844181$); pair $(3,1)$ adds
$J_d(t_1-s)+J(t_1,s_2)$ ($>.844309$).

At $a=0$ normalize any negative image to $R_5 W(0)$. Its arc about
$N_p(0)$ goes from $P_r$ to $P_l^d$ and contains $I$. Indeed the
successive determinants of the radii to $P_r,I,P_l^d$ are positive
and the outer radii make an angle less than $\pi$. Thus it already
supplies $P_r I$, the only upper arc needed from the positive image
in the adjacent case. A negative image alone is therefore impossible
at zero. The two sign sets are closed, disjoint and cover $[0,.064]$,
hence only positives occur. To exclude opposition between $.064$ and
$.088$, use \eqref{eq:asym} at $(b,y)=(.04,P)$. Replace one of the two
deficits $C_5(.088,.064)$ by $C_5(.088,P)$ or by
$T_0(.064,D(.088))-\half[z-M(-D(.088)),N_p(.064)-M(-D(.088))]$ with
$z=-SX(-b,P)$ or $F_5X(b,P)$. Together with $\delta_{\rm sym}(.064)$
these give bounds $>.844861,.844587,.848230$, respectively.

\subsection{The bridging interval and the two maxima}
In the rest of this appendix set $d_0=.064$, $d_1=.088$, $d=.034$,
$d_8=D(d_1)$, $G=L_p(d_8)$, $b_*=.128$, and $a=a_0$, keeping $P_l^d=G+w$
fixed in $\delta_{\mathsf A}(a)$. For $\mathcal B(t)=V(-t,-d)$, the
opposite mesh $.025+.245i/40$ ($0\le i\le40$) has margin $.00005$ and
interpolation factor $<1.000019$. The initial score
$(\cos\theta-1)/2+(2t-d)\sin\theta$ is positive for
$0<\tan(\theta/2)\le.025$. The first vertex of $R_5\mathcal B(t)$
is $X(t,t)$ with neighbours $L_p(t),N_p(t)$, so their cones supply the
upper arcs of $W(t)$. In the lower right sector the support of $W(t)$
from $-w$ to $u$ is first at $L_p(t)$ and then on the arc about
$M(D(t))$. On that arc the normal $u_{-\theta}$ satisfies
$0\le\tan(\theta/2)\le2D(t)$, as is checked at its initial
normal $L_p(t)-M(D(t))$. Consequently
$1-\cos\theta/2-D(t)\sin\theta\le1/2$, supplied by the disk.
Reflection gives the other lower sector and the alternating vertices
give the intervening supports. Hence $R_5\mathcal B(t)$ in $K$ forces
$W(t)\subset K$, excluding this image for $t>a_0$.

At $a_0$, images $1,3$ give $r-2\delta_{\rm sym}(a)-D_{\rm disk}(d_0,d_0)>.84595$,
and image 2 gives deficits $\delta_{\mathsf A}(a),\Delta(d_8,d;P'),\Delta(a,d;P')$
($P'=P'_{-a,-d}$), totalling $>.84638$. For image 0 put
$f(z,e)=F_3T(-z,-e)$, $f_a=f(a,d)$, and (with subscript $2$ denoting
both unit arcs about $-L_p(-e)$ and $M(z)$)
\begin{align*}
 E(z,e;X)&=\Delta(e,-z;f(z,e))_2-J_z^0(X)-J_d(a-e),\\
 C(z,e;X)&=\mathcal B(d_8;f(z,e)\mid M(z))-J_z^0(X),\qquad
 C_8(X)=\mathcal B(d_8;G\mid M(d_1))-J_{d_1}^0(X).
\end{align*}
Testing $V(.039,.078)$ (with $s=.039$, $t=.078$, $p_0=P_{s,t}$, and
$\delta_{\mathsf A}(a)$ in $\mathsf A$) gives all six bounds $>.844138$:
\begin{center}\small
\begin{tabular}{@{}cll@{\qquad}cll@{}}\toprule
$i$ & $\mathsf C$ & $\mathsf E$ & $i$ & $\mathsf C$ & $\mathsf E$\\\midrule
$0$ & $C_8(0)$ & $\Delta(a,0;f_a,p_0)$ &
$3$ & $\mathcal B(d_8;F_s\mid M(s))-3Q_d(s)$ & $E(a,d;0)$\\
$1$ & $C_8(0)$ & $\mathcal B(a;f_a,F_s\mid M(s))-3Q_d(s)$ &
$4$ & $\Delta(d_8,0;p_0)$ & $E(a,d;0)$\\
$2$ & $C(t,s;0)$ & $\min(E(a,d;0),E(t,s;0))$ &
$5$ & $C_8(t)$ & $E(a,d;t)$\\\bottomrule
\end{tabular}
\end{center}
Hence image 4 of $\mathcal B(a)$ holds, placing $f_a$ and its arc about
$M(a)$ in $\mathsf C$. If $x\ge b_*$,
$r-\delta_{\mathsf A}(a)-\mathcal B(d_8;f_a\mid M(a))+J_d(b_*+a)-D_{\rm disk}(a,b_*)>.844154$.
Thus $x<b_*$. Redefine on $[d_0,d_1]$
\[
 H(a,x)=r-\delta_{\mathsf A}(a)-\mathcal B(d_8;f_a\mid M(a))+
 \begin{cases}J_a^0(x),&x\le d_1,\\ J_d(a+x),&x>d_1\end{cases}
\]
(before subtracting the deficit of $\mathsf E$).

For $t\ge.1095$, $V(S_0(t),t)$ has initial score $<0$ up to half-angle
tangent $.015$ and mesh score $<-.0001$ on $.015+.255i/24$
(interpolation $<1.000057$). Take $t=\max(.016,x)$, $s=S_0(t)$,
$p_0=P_{s,t}$ (image 5 excluded from above):
\begin{enumerate}
\item \emph{Image 0 ($>.844137$):} subtract $\Delta(d_0,x;p_0)$ if
$x\le.016$; else with $c=-L_p(t)$, $z=c+\rot(2\arctan(2t))(-w)$, subtract
$\Delta(t,x;z,p_0)_{zp_0\text{ about }c}+Q_d(t)-Q_d(\min(t,d_0))$.
\item \emph{Image 1 ($>.844146$):} for $x\le.12$ split $[d_0,d_1]$ at
$.076$ and use $H(h,x)-\Delta(l,x;F_s)$ on each subinterval $[l,h]$; for
$x>.12$ use $H(d_1,x)-D_*^o+J(x,s)$.
\item \emph{Image 2 ($>.844327$):} $H(d_1,x)-\mathcal B(d_0;P'_{s,t}\mid M(t))+J_t^0(x)$.
\item \emph{Image 4 ($>.844146$):} for $x\le.085$,
$r-\delta_{\mathsf A}(d_0)-\mathcal B(d_8;f(d_0,d),p_0\mid M(-s))-D_{\rm disk}(x,d_0)$;
for $x>.085$, replace $\mathcal B$ by $\Delta(d_8,x;f(d_0,d),p_0)$ and
subtract $.010(d_1-d_0)$.
\item \emph{Image 3 ($y\ge t$):} put
$H_3(x)=r-\delta_{\mathsf A}(d_0)-\mathcal B(d_8;f(d_0,d),F_s\mid M(s))+J_d(x+s)-D_*^o$
for $x\le.106$, and replace $\mathcal B$ by $\Delta(d_8,x;f(d_0,d),F_s)$
(dropping $J_d(x+s)$) for $x>.106$. If $x\ge t_1$,
$H_3(x)+2Q_d(x)+J_d(x-d_0)>.844149$.
\end{enumerate}
In the surviving case (image 3, $x<t_1$),
$H_3(x)+Q_d(x)+Q_d(b_*)+J_d(b_*-d_0)>.844129$ forces $y<b_*$. Testing
$V(s',Y)$ with $Y=\max(t_1,y)$, $s'=S_0(Y)$ (ruling out images 3,5 from
above): images $0,2$ add $D_T(s',Y)$ and image 1 adds $J(d_0,s_1)$
($y<t_1$) or $J(Y,s')+J_d(Y-d_0)$ ($y\ge t_1$), gaining $>.00175$ so
$H_3(x)+.00175>.84409185$. Image 4 inserts $p'=P_{s',Y}$ in $\mathsf C$,
giving $r-\delta_{\mathsf A}(d_0)-\Delta(d_8,x;f(d_0,d),F_s,p')-D_{\rm disk}(x,b)+J_d(b-d_0)$
with $b=d_0$ ($y<t_1$, $>.844159$) or $b=t_1$ ($y\ge t_1$, where
$p'\in[.4936,.5]\times[-.167,-.1414]$ minimizes
$\half[F_s,p']+\half[p',Z(x)]$ at $(.4936,-.1414)$, giving $>.844285$).

The endpoint substitutions in $a\in[d_0,d_1]$ are justified by
differentiation: with $b(a)=r-\delta_{\mathsf A}(a)$ and $f=f_a$,
$b'+l_f<-.00656$ for $H$ even with $3J_d'(2a)/2$ or $J_d'(a+b_*)$ added
($l_f=\half[G-f,f']+f_x-1/2$); with fixed successor $Z_1$,
$b'+\half[G-Z_1,f']$ is $>.00196$ for $Z_1=F_s$ (even minus
$J_d'(b_*-a)$), and adding $Q_d'(a)$ for $Z_1=P_{s,t}$ gives $>.01152$
for $x\le.085$ and $>-.010$ for $x>.085$. All checks are verified on
$[0,.128]$ split at $.016,.064,.085,.088,.106,.1095$, the bend of $S_0$,
and $.12$ ($12,36,24,6,24,6,6,12,12$ panels) in \file{verify_gc16.py} and
\file{verify_gc17.py}.

\section{Prices for the two lower sectors and the upper chart}\label{ap:local}
\subsection{Two-direction obstruction}
For $.088\le y\le.1335$ set $\Delta_y=P-y$, $b=y-.90\Delta_y$,
$s=.10984-1.40\Delta_y$, $\theta_\delta=-2\arctan(.9625\Delta_y)$, and
form the unit seven-cycle $(v_0,\dots,v_6)$:
\begin{align*}
 v_0&=L_p(s),& v_2&=-M(s),& v_1&=\meet(v_0,v_2),& v_5&=N_p(-b),\\
 v_4&=v_5+\rot(\theta_\delta)v,& v_3&=\meet(v_2,v_4),& v_6&=\meet(v_5,v_0).
\end{align*}
Nonedges are $<1$ and the cones at $v_2,v_5,v_0$ contain $u,-v,-w$.
Rail contacts give $g_W'(0)=-(2s-b)<-.044$; differentiating
$h'=Jn\cdot x_W(n)$ via \eqref{eq:lip} gives $h+h''\in[0,1]$ a.e., and
$1-1/\sqrt3\le h\le1/\sqrt3$ implies $|g_W''|\le\sqrt3$, keeping $g_W$
strictly nonzero through $2\arctan(.02)$ (and by antiperiodicity near
$\pi/3$). On the mesh $z_i=2\arctan(.02+.25i/24)$ and $\pi/3-z_i$
($0\le i\le24$), $g_W<-.00015$ with gap $\le1/48$ (interpolation factor
$(1-1/(2\cdot96^2))^{-1}$ on $g_W+3/2$), forcing a dihedral placement.
With $C^+=p_y$, $E^+=-R_1p_y$, $A^-=\mathcal T(-p_y)$,
$(A^+,C^-,E^-)=(F_3A^-,F_3E^+,F_3C^+)$, the six projections
$A^+\cdot v_6$, $-C^+\cdot v_1$, $-E^+\cdot v_4$, $A^-\cdot v_6$,
$-C^-\cdot v_1$, $E^-\cdot v_3$ exceed
$1/2+(.25+4(y-.088))\Delta_y$ (\file{verify_gc15.py}; $24,12,12$ panels
cut at $.125,.132$). Pulling back gives the reflected-pair bound in
Lemma~\ref{lem:coarse} (using $\pi/6-2\arctan(2y)\le4\Delta_y$ for
$y\ge.1$).

\subsection{Sector paths for the coarse bounds}
Put $\xi=t$ if $t\ge.01$ and $0$ otherwise, $y=\max(t,.01)$, $s=s_c(y)$,
$e=T(s,y)$, $f=f_s$, $B_y=-N_p(y)$, $E_y=B_y-R_1p_y$, $C_y=M(y)+p_y$,
$H_\xi=H(\xi)$, $Z_\xi=Z(\xi)$, and
$D_0(b,x)=H_0/2+\pi/24+Q_d(b)+Q_d(x)$. For $V(s,y)$, the three interior
breaks on $[0,\pi/6]$ are the arguments of $Z(s)-e$,
$R_{-2}(f-F_5Z(s))$, $R_2(F_5B_y-F_5e)$ with triples
$1\bar64,\bar2\bar64,\bar204,\bar20\bar5$. The first score is
$(\cos\theta-1)/2-(2s-y)\sin\theta$, and the third has constant
$-1/2$ and vector $e+R_{-2}f+R_2F_5B_y$ of norm $<1/2$.
The other two constants are $1/2$, so the strict test at $\pi/6$
and sine interpolation imply negativity. Reflection supplies the rest.
The cone orders and these bounds are checked by \file{chk7} also for
$s_c(y)\le s\le.10985$ on the smaller $y$ window in the second test.
Use the upper path of Lemma~\ref{lem:coarse} throughout.
The default lower bounds are $D_0(a,\xi)$ ($\mathsf E$) and
$S_{\mathsf C}(a)+\max\{Q_d(\xi)-Q_d(a),J_d(a+\xi)-J_d(2a)\}$ ($\mathsf C$),
noting $\arg(G-M(a))\le-2\arctan(a+P)$. Below, parenthesized strings
denote their $\mathcal P$-price (strings starting at $D^\circ$ in
$\mathsf E$ are reflected and reversed):
\begin{itemize}
\item $R_1$: $\mathsf E=(F,H_\xi,R_1f,N_p(a),D^\circ)$.
\item $R_4$: $\mathsf C=(D^\circ,G,F_3E_y,(F_3e)_{F_3B_y},Z_\xi,B^\circ)$
($y\ge.1$) or $(D^\circ,G,F_3e,(M(-s)+n_4)_{M(-s)},Z_\xi,B^\circ)$
($y\le.1$; $n_4=p_{(y-s)/2}$ if $\xi>0$, else $u$; second centre $F_3Z(s)$).
\item $R_2$: $\mathsf E=(D^\circ,L_p(a),R_2e,(C_y)_{M(y)},Z_\xi,B^\circ)$;
for $y\le.1$, the same path with $G$ for $L_p(a)$ also bounds $\mathsf C$.
For $y\ge.1$ with $\delta_y=\pi/6-2\arctan(2y)$,
$D_y=\half\tan(\pi/6-\arctan(2y))$, if default $\mathsf C$ plus new
$\mathsf E$ does not suffice then $[G,C_y]>0$; mixing the obstruction
point (excess $>.068\delta_y$) in ratio $y/D_y$ with its disk contact
adds $.068\delta_yy^2/D_y$ once (using $(D^\circ,G,C_y,Z_\xi,B^\circ)$
when on $\mathsf C$).
\item $R_3$: $\mathsf E\ge D_0(\max(a,y),\xi)$ and
$\mathsf C=(D^\circ,G,-f,Z_\xi,B^\circ)$ (inserting
$(M(s)+n_3)_{M(s)}$ after $-f$ for $y\le.1$, with $n_3=p_{(s+y)/2}$ if
$\xi>0$, else $p_s$). Only $a<.11$, $y\le.1$ survives; applying
$V(.0772,.12)$ (subscript $1$, $m_1=.12>t$) replaces $\mathsf E$ by
$(F,H_\xi,e_1,(E_1)_{B_1},N_p(a),D^\circ)$ ($R_0$),
$(F,H_\xi,R_1f_1,N_p(a),D^\circ)$ ($R_1$),
$\mathcal P(D^\circ,L_p(a),R_2e_1,(C_1)_{M(m_1)},Z(m_1),B^\circ)+Q_d(\xi)-Q_d(m_1)$
($R_2$, following the disk from $p_{m_1}/2$ to $p_\xi/2$),
$D_0(m_1,\xi)$ ($R_3$), or $\mathsf C$ by
$(D^\circ,G,-f,F_3e_1,Z_\xi,B^\circ)$ ($R_4$, with $D_0(a,\xi)$ on
$\mathsf E$).
\item $R_0$: $\mathsf E=(F,H_\xi,e,N_p(a),D^\circ)$ ($y\le.07$),
inserting $(E_y)_{B_y}$ after $e$ for $y>.07$. For $y\ge a$ replace the
direct closing chord by the disk path, adding
$Q_d(a)-Q_d(y)-2Q_d'(y)(a-y)$. Indeed the direct price varies from
$a=y$ by $[E_y-D^\circ,j](a-y)/2=2Q_d'(y)(a-y)$, while the disk path
varies by $Q_d(a)-Q_d(y)$. This correction is nonpositive for $a\ge y\ge.095$.
\end{itemize}
All rejected cases exceed $.844081$ in \file{gl16_verify.py}; on every
surviving cell $B(t)$ lies between $e$ and $N_p(a)$ in polar order, and
replacing $Z(a)$ by $Z(t)$ after $I_c$ adds $(1-c_a)(t-a)/2=az$.

\subsection{Cone and column details for the upper chart}
Write $d=D(y)$, $x=X(b,y)$, $Y=X(-b,d)$. The arguments $\xi,\zeta$ of
$e_1,e_2$ in \eqref{eq:jac} are $90^\circ+\arg(L_p(y)-N_p(b))\mp\arcsin(\sqrt{z_0}/2)$.
On the full chart $1/4\le z_0<.60$, $a'<.162$, and $z_0>y-b$ (minimized
at $b=-a$, where $1/4+a^2-2a+(a'-a)(r+a-1)\ge.003424-.058(.030)>0$),
giving $60^\circ<\xi<90^\circ<\zeta\le120^\circ$ (with $e_2\cdot k=0$
only at $(-a,a')$). On the interior,
$\nabla\beta=e_1/(e_1\cdot j)$ and $\nabla\chi=e_2/(e_2\cdot k)$
have positive dot products with $X$. Thus $\beta,\chi$ increase
strictly on outward rays, with the boundary values obtained by
continuity.

For the strict parameters of Lemma~\ref{lem:chart}, write
$\theta=120^\circ-\zeta(-b,d)$, $\vartheta=120^\circ-\xi(-b,d)$.
Taking
$\omega=\arg(M(d)-L_p(y))$, we find the vertex cones of
$SY,N_p(b),x,L_p(y),M(d)$ to be
$[\theta,\vartheta]$, $[\vartheta+180^\circ,\xi+180^\circ]$,
$[\xi,\zeta]$, $[\zeta+180^\circ,\omega+180^\circ]$,
$[\omega,\theta+180^\circ]$, strictly ordered by
$0<\theta<\xi-60^\circ<\omega-120^\circ<\vartheta<\zeta-60^\circ<60^\circ$
(all widths $<60^\circ$, verified at extrema in \file{gc12_chamber.py}).
The squared norm of the fourth score vector $SY+R_{-2}M(d)+R_2x$
has negative partial derivatives on the tested box. Evaluate it at
$(.031,.11)$ for $y\ge.11$ and at $(.05,.104)$ otherwise, since
$\Psi(.05,.11)<0$ and both partials of $\Psi$ are positive.

For slants 1 and 4 use $x$. Both normals are within $.11$ rad of
vertical, and
$(1-.11^2/2)X(.031,.106)_y+.11X(.031,P)_x>1/2+\bar h(a)$.
For the opposites of 2 and 6 use $M(d),M(d)+u$, respectively, with
excess $s_a(d-a)>\bar h(a)$. Slant 5 uses $L_p(y)$.
For slant 3 the cone at $N_p(b)$ contains $-q$ when
$\vartheta\le\arg q$. Otherwise increase $b$ at fixed $y$.
The angle $\vartheta$ decreases in $b$ and increases in $y$ by
\eqref{eq:jac} and $D'<0$. At $(a-\bar h(a)/s_a,P)$ it is already
below $\arg q$ (\file{strips} in \file{gl16_relock.py}). Thus the
transition occurs at some $\tilde b<b_e$. There the opposite contact
gives $q\cdot SY=1/2+s_a(a-\tilde b)>1/2+h$. Both coordinates of
$Y$ decrease with $b$ and $Sq$ has positive coordinates, so
$q\cdot SY$ was at least as large at the original $b$.

Along the chord $y_sx_s$, $(y_s-N_p(-b_0))\cdot(x_s-y_s)>.01215$, so
convexity of $\beta,\chi$ makes $\beta$ strictly increasing and
$\chi\le a'$, with $\chi(z)\ge a$ outside the open unit disk at $Q$;
replacing any interior subsegment by the base arc increases signed area.
Differentiating the column integrals leaves $([x_s,x_s']-[y_s,y_s'])/2$,
which plus $\mathrm d_s[x_s,y_s]/2$ yields $\half[x_s'+y_s',y_s-x_s]$.

Only for the sharp comparison, impose the window of
Lemma~\ref{lem:window}. For $b\le.08$ and $a\le y\le D(a)$,
\[
 X(b,y)_y-I_y\le X(.08,D(.1223))_y-X(.1223,.1223)_y<-.00286199 .
\]
Indeed the height increases with both chart variables by
\eqref{eq:jac}, $D$ decreases, and
$I_y=-r/2+a/2+\sqrt{1-(1/4+ra)^2}$ increases on this window.
For $a\le y'<y$, $X(b,y')$ is below and to the right of $X(b,y)$,
with nonpositive first coordinate. It lies between the rays to $I$
and $X(b,y)$ and below their joining segment, hence in their triangle
with $0$. This proves the assertion for the columns below $RT$.
Integrating the indicator of $K$ over the remaining paired columns
under $(b,y)\mapsto(-b,D(y))$ gives the wing integrals.

\section{Selecting a regular position}\label{ap:regular}
All constants below are at $a=\cc$. We have
$g_{R_i W}(\theta)=(-1)^i g_W(\theta)$ and
$g_{F_i W}(\theta)=(-1)^i g_W(-\theta)$, so the product of the two
samples is $\Dih$-invariant.

\subsection{Failures, switches, and the upper affine bound}
Assume $W\subset H$ with $h_W(p),h_W(-q)\le1/2$.
The contacts $M(d)+u$ and $N_p(b)$ give $d\ge-a,\ b\le a$.
Since the circumradius of $H$ is below one, width one gives $0\in\intt W$.
Apply the arc tests following \eqref{eq:common} with $d\ge-a$ on
$H(a)U_2$ and with $b\le a$ on the old $P_r I$ arc. They give
$c\le D_0$ and all old circular rows except possibly those of $IT$.
The remaining exits are across the lower chord $U_2T_e$ or the upper
path $\Pi=I,T,R,\Up,\Gamma,\Vp$.

Let $n_l$ be the outward unit normal to $U_2T_e$ and $Z_s=Z(s(0))$. Since
$n_l$ lies between $U_2-Z$ and $E^-$, with $E^-\cdot U_2>1/2$, a lower
exit implies $E^->0$. Also $n_l$ lies between $T_e-Z_s$ and $T_e-Z_b$,
with $(T_e-Z_s)_y<0$. If $d\ge-s(0)$ the disk at $M(d)+u$ supplies
the first bound at $T_e$, and the last arc supplies the second. A lower
exit therefore gives $d<-s(0)$. Put $X_f=j/(2m\cdot j)$ and
$L_f=X_f-Z_s$ ($|L_f|=1$). Any $x\in W$ with $m\cdot x\ge1/2$ writes
$x-X_f=tj+\gamma Jj$; if $\gamma\ge0$,
$L_f\cdot(x-X_f)=\frac{L_f\cdot j}{m\cdot j}m\cdot(x-X_f)+\frac{[m,L_f]}{m\cdot j}\gamma\ge0$,
violating the disk at $M(d)+u$. Hence $\gamma<0$, giving
$(-C^-)\cdot x>m\cdot x\ge1/2$, so $C^-<0$ (needing only $C^+\le0$ and
$d<-s(0)$); under $F_5$, the same $x$ has $\gamma>0$, preventing a second
lower failure.

At an upper exit take the radial intersection $z\in\Pi$ and the
actual point $\lambda z\in W$, $\lambda>1$. The two unit disks give
$b\ge\beta(\lambda z)>\beta(z)$ and $c\ge\chi(\lambda z)>\chi(z)$.
Both roots increase radially since the four projections on $v,w,j,k$
are positive there. Along $\Pi$, $\beta$ decreases strictly and $\chi$
is nondecreasing. On $IT$ and $\Gamma$ this follows from the chart
coordinates. On $T\Up$, convexity of the inverse coordinates suffices,
since the derivative of $\chi$ starts at zero and that of $\beta$
ends negative. The endpoint values are
\[
 \begin{array}{c|rrrrr}
 & I & T & R & \Up & \Vp\\\hline
 \beta & a & B_T & b_0 & -b_0 & -B_T\\
 \chi  & a & a   & c_0 & d_0  & D_0
 \end{array}
\]
Thus an upper exit implies $c>a$, whence $C^->0$ (by
$SL_p(c)=M(c)$) and $A^->0$ (project the upper path on $Sq$, whose
two coordinates are positive, using the lower left corner $\Vp$).
Pulling back the tested slants gives the following alternatives.
\[
\begin{array}{c|c|c|l}
 \text{Exit and signs}&\text{Map}&(C^+,E^+)\text{ pulled back}&
       \text{Further restriction}\\\hline
 \text{lower},\ A^-\le0&F_5&(C^-,A^-)& C^-_{\rm new}=C^+\le0\\
 \text{lower},\ A^->0\ge A^+&R_2&(E^+,A^+)&
       C^-_{\rm new}=E^->0,\ A^-_{\rm new}=C^-<0\\
 \text{lower},\ A^-,A^+>0&F_4&(-A^-,-E^-)& C^-_{\rm new}=-A^+<0\\
 \text{upper}&S&(-C^-,-A^-)& C^-_{\rm new}=-C^+\ge0
\end{array}
\]
In the first row the reflected witness above excludes a lower exit.
The second row excludes both exits. The last two rows allow only
a second lower or a second upper exit, respectively.

Suppose $W$ and $SW$ both exit above, through radial intersections
$x,y\in\Pi$ respectively. Reflection sends $(b,c,d)$ to $(-b,d,c)$.
Hence $\beta(x)+\beta(y)<0$, $\chi(y)<D(\chi(x))$ and
$\chi(x)<D(\chi(y))$ by the two strict disk bounds and $d\le D(c)$.
Closed $IR$ forces the partner onto $\Up\Vp$ by $\beta$.
Closed $\Up\Vp$ forces the partner onto $IR$ by $\chi$.
But if $y=Y_\lambda$ then $\beta(x)<\beta(z_\lambda)\le B_T$,
so $x=z_t$ with $t<\lambda$, contrary to
$\chi(x)\ge\chi(z_\lambda)=D(\chi(y))$. Both intersections therefore
lie in open $R\Up$, with $c,d>c_0$. Evaluating $J_5$ at $24^\circ$ using
$Sy,x,M(d)$, the $-v$ side, and $L_p(c)$ yields
$J_5\ge2\min_{z=R,\Up}u_{96^\circ}\cdot z+\cos12^\circ+2c_0\sin12^\circ-2>.11179$.

More generally, set $n_i=R_iu_{\delta_u}$ ($i=0,1,2$),
$P_u=\Up-N_p(-b_0)$, $Q_u=\Up-L_p(d_0)$, $E_u=L_p(c_0)-M(d_0)$, and solve
$-n_2=-\lambda w+\mu E_u$ ($\lambda,\mu>0$). For any $y\in SW$, disk
projections give $-b\ge B(y):=-b_0+P_u\cdot(y-\Up)/(P_u\cdot j)$ and
$d\ge C(y):=d_0+Q_u\cdot(y-\Up)/(Q_u\cdot k)$. Bounding $h_W(n_0)$,
$h_W(-n_1)$, and $h_W(-n_2)$ by $Sy$, $N_p(-B(y))$, the $-w$ side, and
$M(C(y))$ gives
\begin{equation}\label{eq:affineU}
 g_W(\delta_u)\ge n_0\cdot Sy-n_1\cdot N_p(-B(y))-\half
 -\lambda/2-\mu(1+E_u\cdot M(C(y))),
\end{equation}
which vanishes at $\Up$ by \eqref{eq:top} with gradient
$a_*=Sn_0+(n_0)_yP_u/(P_u\cdot j)-\mu(E_u)_yQ_u/(Q_u\cdot k)$. Its
projections $a_n=a_*\cdot n$, $a_J=-a_*\cdot Jn$ are positive
(Section~\ref{s:free}). Hence the bound is positive at $y$ on
$R\Up\setminus\{\Up\}$. This boundary point itself belongs to $SW$ by
convexity with zero. Interchanging $W$ and $SW$ gives positivity
at the other sample, since $g_{SW}(\delta_u)=g_W(-\delta_u)$.

\subsection{The lower pair and coordinate ordering}
In the third row of the switch table both $W$ and $\mathcal TW$ satisfy
the two slants. If both fail at $n_l$, the $u$ contact of
$\mathcal TW$ has ordinate $b$, so $y=b+a\ge0$. Set $z=d-d_*$,
$P_1=X_*-D_*$, $P_2=Y-B_*$, $E_*=X_*-Y$, $E_l=P_*-D_*$.
Decompose $n_l=a_1P_1+b_1E_*$ and $\mathcal Tn_l=a_2P_2-b_2E_*$
with $a_i,b_i>0$, and put
$\lambda_1=-a_1(P_1)_y/b_1>0$, $\lambda_2=-a_2(P_2\cdot j)/b_2>0$.
The disks at $D_*+zJu$ and $B_*+yj$ bound the supports at $P_1,P_2$.
Use the failed rows at $X_*$ and $Y$, respectively, and
$h_W(-E_*)=1-h_W(E_*)$ to get
\[
 E_*\cdot X_*+\lambda_1z<h_W(E_*)<E_*\cdot X_*-\lambda_2y .
\]
Thus $z<0$ and $0\le y<-\lambda_1z/\lambda_2$. For
$s=2(X_*+R_{-2}P_*-R_{-1}B_*)=u_\epsilon$ ($0<\epsilon<\pi/6$), solve
$-s=\alpha_1P_1+\beta_1E_*$ and $R_2s=\alpha_2m-\beta_2E_l$
with positive coefficients, use
\begin{align*}
 h_W(-s)&\le\alpha_1(1+P_1\cdot(D_*+zJu))+\beta_1 h_W(E_*),\\
 h_W(R_2s)&\ge\alpha_2/2-\beta_2(1+E_l\cdot(D_*+zJu)),\\
 h_W(-R_1s)&\ge -R_1s\cdot(B_*+yj).
\end{align*}
The second estimate evaluates at a point of $m$-projection at least
$1/2$. On replacing $h_W(s)$ by $1-h_W(-s)$ the constants cancel by
\eqref{eq:bottom}. We obtain $g_W(\epsilon)\ge k_dz+k_by$, where
$k_d=-\alpha_1(P_1)_y-\beta_2(E_l)_y$, $k_b=\beta_1\lambda_2-s_y<0$
and $k_d-k_b\lambda_1/\lambda_2<-.13011$. The bound is positive.
Apply the same argument to $\mathcal TW$ to get $g_W(-\epsilon)>0$.

For $J_5$, let $L_W(t)$ denote the expression maximized. It is
$72^\circ$-periodic, and $L_{\mathcal TW}(t)=L_W(24^\circ-t)$.
We bound it below on $[12^\circ,48^\circ]$ for both positions.
If the supports at $a_1,a_2$ are at least $1/2$, subadditivity in the
opposite directions gives, for a unit $\nu$ in their short cone,
\[
 h_W(\nu)\ge1+\nu\cdot Q(a_1,a_2),\qquad
 Q(a_1,a_2)=-\frac{a_1+a_2}{2(1+a_1\cdot a_2)} .
\]
In the table $Q$ denotes this full bound. A point denotes its
projection, a segment the smaller endpoint projection. Both positions
meet the lower chord along an exit ray and have a $u$ contact in
$[Z,Z_s]$, so each segment contains an available point. The first
entry uses $\sin t>0$. Put $\tau_m=\arg(\mathcal Tm)-72^\circ
\in(15^\circ,36^\circ)$.
\begin{center}\small
\begin{tabular}{@{}cll@{}}\toprule
$i$ & \multicolumn{2}{c}{Lower bound at $t+72^\circ i$}\\\midrule
$0$ & $Z$ ($t\le15^\circ$) & $\mathcal T[U_2,T_e]$ ($t\ge15^\circ$)\\
$1$ & $Q(v,\mathcal Tm)$ ($t\le\tau_m$) & $Q(\mathcal Tm,w)$ ($t\ge\tau_m$)\\
$2$ & $Q(m,-u)$ ($t\le36^\circ$) & $Q(-u,-v)$ ($t\ge36^\circ$)\\
$3$ & $\mathcal T[Z,Z_s]$ & \\
$4$ & $Q(-w,u)$ & \\\bottomrule
\end{tabular}
\end{center}
Minimizing each sum $1/2+V\cdot u_t$ over endpoint choices and the
four subintervals gives $>-.10642$ (check interval endpoints and
$-V/|V|$ when present). Reflection covers the other half-period.
Since $L_W(t+\pi)=-L_W(t)$, this gives $J_5<.10642$
(\file{gc19_branch.py}, \file{verify_gc3.py}, \file{verify_gc4.py}).

Finally suppose $b>f$. Under $R_2$ the $u$ contact has ordinate
$-b<-s(0)$ and the new $C^+$ is the old $E^+$. The $X_f$ argument
gives $E^-<0$. At $P_q=k/(2q\cdot k)$ the unit vectors
$P_q-M(-s(0)),P_q-N_p(s(0))$ positively span $q$, and the second
has negative $j$ component. If $d\le-s(0)$, the actual disks at
$M(d),N_p(b)$ would bound both projections by those of $P_q$, strictly
for the second, contradicting $h_W(q)\ge1/2$.

If $A^-\le0$, use $F_1$. Its slants are $A^-,E^-$, its new $b$ is
$-d<s(0)<f$, and its new $A^-,E^-$ are the old $C^+,E^+$, excluding
both exits. If $A^->0$ and $C^-\ge0$, use $S$. Its slants are
$-C^-,-A^-$, its new $b$ is $-b<-B_T$, and its new $C^-\ge0$.
Otherwise $F_3$ exchanges $b,c$, keeps $d$ and uses $E^-,C^-$.
Both hands have $C^-\le0$, so $c\le a$ in each. The bound on $d$
excludes a lower exit. Take a hand with $b\le f$ if available.
Otherwise put the larger coordinate first. Now $f\le c\le b\le a$,
and the unit vectors from $N_p(f)+v,L_p(f)+w$ to
$(0,r/2+f/2-\sqrt{1-(1/4-rf)^2})$ span both $-A^\pm$ positively.
Their products with $j,k$ respectively are negative. The two disk
bounds therefore give $A^\pm>.003$.

\section{The estimates for finite movements}\label{ap:finite}
Here we supply the motion bounds for Lemma~\ref{lem:selector} at step
\eqref{eq:constants}. By the opposite disk,
$h_W(m+\delta t)\le h_W(m)+\delta t\cdot x_W(m)+\delta^2|t|^2/2$ for
unit $m$ and tangent $t$. For a turn $\le Te$, the restoring translation
has norm $\le Te/\sqrt3+T^2e^2/2$, points move by $\le2Te/\sqrt3+T^2e^2/2$,
contacts drift by another $\le Te$ via \eqref{eq:lip}, and by
\eqref{eq:clock} clock derivative $d_m$ reaches excess $\lambda e$
whenever $d_m(T-T^3e^2/6)-3T^2e/4>\lambda$ and $d_m>5Te$.

\subsection{Right starts and the upper rows}
Let $f\le c\le b\le a$, $\Delta=a-b$, $D_m=b+c-d$, $\beta_q=q_y/r$,
$\kappa_q=q_x+\beta_q/2$, $Q_r=62.72$. Write the original $q$ contact as
$Y=(1/2+\sigma_q)q-\xi Jq$ (opposite $Y-q$), so $0\le\sigma_q\le s_a\Delta$
and
\begin{equation}\label{eq:qdisc}
 (1+\sigma_q-s_a\Delta)^2+(a+c_a\Delta-\xi)^2\le1 ,
\end{equation}
giving $\xi\ge a+c_a\Delta-\sqrt{2s_a\Delta-s_a^2\Delta^2}>.053$. The
$M(d)$ disk gives $d\ge Y_y-\sqrt{1-(1/2+Y_x)^2}$, so $d+s(0)>.015$, and
\[
 d\ge D_r(\Delta):=(Y_r)_y-\sqrt{1-(1/2+(Y_r)_x)^2},\qquad
 Y_r=q/2-(a-\sqrt{2s_a\Delta})Jq .
\] Applying the projection
$(p_x,-p_y)\cdot Y>.502$ to $F_3W$ gives strict $p$ margin $.002$, and
Appendix~\ref{ap:regular} gives $A^\pm>.003$ (settling $-q$ on the $R_5$
hand).

By \eqref{eq:point} (with $|k_\nu|<13$, support errors $\le23Q_re^2<1600e^2$),
the original $-q$ and rotated $p$ velocities per unit excess are
\[
 E_2=\frac{\beta_qc-\kappa_qd-\xi}{D_m},\qquad
 E_2-\beta_q=-\frac{\beta_qb+(\kappa_q-\beta_q)d+\xi}{D_m}.
\]
For $\Delta<g_0$, $d\ge D_r(g_0)$ gives $E_2<-.1$, proving the original
slant test. For $\Delta\ge g_0$, if both hands fail their slant then
$\sigma_q\le\eps_q:=20e$ and $\xi\le a+\eps_qc_a/s_a<.125316$. With
$d_z=a-f$, $Y_0=q/2-\xi Jq$,
$D_-=(Y_0)_y-\sqrt{(1+\eps_q)^2-(1/2+(Y_0)_x)^2}$,
$t=s_a-c_a(a-\xi)$, $q_0=((a-\xi)^2-2\eps_q-\eps_q^2)_+$,
$z=q_0/(t+\sqrt{t^2-q_0})$, we have $\Delta\ge z$, $d\ge D_-$, and
adding the two failed rows cancels $\sigma_q$ to force
\[
 U_0(a)\{\beta_qf+(\kappa_q-\beta_q)D_-+\xi\}
 -(\beta_qa-\kappa_qD_--\xi)_+(1-z/d_z)_+<2(1600e)(.54)/L_* ,
\]
contradicting the lower bound $.00347411$ on 1024 intervals
(\file{overlap} in \file{ledger.py}).

For \eqref{eq:tilt} with drift $\le31e$, the first row holds if
$\alpha U_0(-b_{\rm in})-\lambda\ge T_{31}:=e\{31/(H_0+a)+1/(2(H_0+a)^2)\}$.
On the $R_5$ hand $b_{\rm in}=-c$, so use $(\alpha-L_*)U_0(a)>T_{31}$.
On the original hand with $\Delta<g_0$ we have $b_{\rm in}\ge a-g_0$.
Since $U_0(-b_{\rm in})$ increases with $b_{\rm in}$, it suffices that
\[
 \alpha U_0(g_0-a)-L_*-T_{31}\in(5.4053,5.4055)\cdot10^{-10}.
\]
For the other original starts the difference is affine on $[f,a-g_0]$.
The second row holds if
$\lambda-\kappa(b_{\rm in}-f_1)>e(31\kappa+\kappa^2/2)$.
For $\Delta\ge g_0$ a failure at rest implies $b>f+.00005$, so check
the affine inequality at $f+.00005,a$. For $\Delta<g_0$ use $L_*-.99$.

The transported centres $N_p(b),L_p(c)$ have velocities
$-v-W_jj$ and $W_kk$ per unit excess, where
\[
 W_j=\frac{1/2+(c+d)/(2r)}{D_m},\qquad W_k=\frac{1/2+(d-c/2)/r}{D_m},
\]
with $v,j,k$ residuals bounded by $Q_re^2$, $eE_j=Q_re^2(a+11.25)$, and
$eE_k=Q_re^2(1/.13+a+r+12)$ (using $0<W_j<7.5$, $0<W_k<8$,
$\nu\cdot k>.13$ on $IT$). A failed $R_5$ $p$-test with $\Delta\le le$
forces $\Delta/e\ge J_l(d)$, where
\[
 J_l(d)=\frac{1}{s_a}\left(\frac{L_*U_0(a)\{\beta_q(a-le)+(\kappa_q-\beta_q)d+a-\sqrt{2s_ale}\}}{2a-d}-1600e\right).
\]
For $\Delta\le.9e$, $J_{.9}(d)+L_*W_j(a,a,d)-E_j$ is tested at endpoints
$D_r(.9e)$ ($>3.326426065876>B_1$) and $D(f)$ ($>3.33$). For
$.9e<\Delta\le8e$ use $.9+L_*W_j(a,a,D_r(8e))-E_j$, and for $\Delta>8e$
use $8-E_j$. For $\Delta\ge g_0$, taking
$\omega=(b-f)/(a-f)-.000007\in(0,1)$ makes the transported disk stay
below the $(1-\omega,\omega)$-combination of the two terms in
\eqref{eq:right} (using $.000007V_0>Q_re$ and
$(f_1-f)g_0/(a-f)>e(B_1+E_j)+.000007(a-f_1)$). For $IT$ and \eqref{eq:fan},
when $a-c\le8e$,
$L_*W_k(a,a,d)-J_8(d)+8e/(2r\cdot.108)+1.4(8e)/.108^2+E_k<3.32$ at
$D_r(8e),D(a-8e)$ (else $W_k<8$ suffices), which also verifies
\eqref{eq:tu} via $3.32(n\cdot k+21e)+441e<.46$. On $\Gamma$ and
\eqref{eq:VP}, the exact identity
$m^\Gamma_\lambda\cdot(Y_\lambda-L_p(d))-1=(d_\lambda-d)m^\Gamma_\lambda\cdot k-\half|m^\Gamma_\lambda-Q^-|^2$
($Q^-=Y_\lambda-L_p(d_\lambda)$) gives clearances $>.0007$ ($d=a$) and
$>.00004$ ($d=.1405$) on 2048 intervals, while $(D_0-a)\mu_t>.0001$.

On the $R_5$ hand, put $y_*=X(-.1185,D_0)$, $P_*=y_*-N_p(-.1185)$,
$F_*=y_*-G$. Any moved point $z$ obeys $P_*\cdot(z-y_*)<-.0002$ (from
$b_{\rm rot}\le-f+31e$) and $F_*\cdot(z-y_*)\le0$. Every tested normal
from $I-Q$ through $\Gamma$ lies in their positive cone with $P_*$
coefficient $>.09$ (paying the $30e$ tilt allowance), and through the
charged arc with coefficient $>.0017$ (paying $.6e$).

\subsection{Left starts, curved transfer, and auxiliary return}
Use $P_u,Q_u$ from Appendix~\ref{ap:regular}, $P_T=T-N_p(B_T)$,
$P_R=R-N_p(b_0)$, $Q_R=R-L_p(c_0)$, and $V_n=V\cdot n$, $V_J=V\cdot Jn$.
A failure of \eqref{eq:fan} at angle $\phi$ ($r_\phi=3.34(n\cos\phi+Jn\sin\phi)\cdot k\in(.45,.46)$)
gives $H_y\cos\phi+S_y\sin\phi>\max(-.57e,r_\phi e-\ell\sin\phi)$,
forcing $-S_y<.57\ell/(r_\phi+.57)<.57\ell$ (or $<.57\ell/1.03$ for
\eqref{eq:tu}), hence $H_y>-.58e$ by \eqref{eq:corner}. Projecting the
$L_p(d')$ disk onto $Q_{43}=Z_{43}-L_p(\chi(Z_{43}))$
($Z_{43}=T+.43(\Up-T)$) and $N_p(-b')$ onto $P_u$ yields $d'>.1274$ and
$b'\le b_0+30e$.

For curved failures, radius of curvature at most three gives
$h(u_{\theta+t})-u_{\theta+t}\cdot X(\theta)\le3(1-\cos t)$,
where $X(\theta)$ supports $K_a$. Indeed integrate the projection
of the velocity $\rho(\varphi)Ju_\varphi$ in normal angle, taking
$\rho=0$ on vertex cones. The neighbourhoods of radius $.00036+55e$
used here meet no straight segment normal. Applying this at both
signs of $t$ bounds tangential drift at deficit $\epsilon$ by
$(\epsilon+1.5t^2)/\sin t$. For $t=\zeta=.00036$ add the normal
deficit and at most $3(55e)$ for the change of supporting point,
giving $R_e$. For a stationary failure on $\Gamma$ project onto the
radii $Y_\lambda-N_p(-b_\lambda),Y_\lambda-L_p(d_\lambda)$ as in
Step 4. On the charged circle use $Y_t^p-N_p(-z),Y_t^p-G$ instead,
the second being the normal itself. These give the stated bounds
$.00322,.000184$ and $D_0-10.3e$. The projections $Sq\cdot y$
exceed $.53,.52,.503$ near $\Up$, on $\Gamma$ and on the charged
arc, respectively. For $x\in W'$
failing \eqref{eq:it}--\eqref{eq:fan}, $L_p(c')$ forces $c'\ge a+3.33e$;
solving $Sq\cdot Z_c=.52$, $w\cdot Z_c=1/2$ gives $\nu\cdot(Z_c-Q)<.999$
on the cone, forcing $h_{W'}(Sq)>.52$. If $b'\le B_T$, an $IT$
failure gives $H_x>3.34en\cdot k$. Indeed $P_T\cdot(x-T)\le0$ and
$P_T\cdot k>0$, and $P_T,n$ span the $IT$ normals. For a tilted or
fan failure use $H_x+u_0 S_x>-.57e/c_\phi$, taking
$(u_0,c_\phi)=(\rho,1)$ or $(\tan\phi,\cos\phi)$, respectively.
The $Q_u$ disk bound gives
\[
 ((Q_u)_J-u_0(Q_u)_n)S_x
 <(.1405-d_0)Q_u\cdot k+.57e(Q_u)_n/c_\phi .
\]
The coefficient is positive and the quotient is $<-.02\ell$.
Thus $H_x>-.58e$ for these two failures even if $b'>B_T$.
For $IT$ with $b'\le B_T$ take $(u_0,c_\phi)=(0,1)$.
Projecting on $P_R,Q_R$ proves \eqref{eq:counter}.
Only $y\in W$ is subject to \eqref{eq:corner} here.

When $H_y\ge-.58e$, using $u_{96^\circ}\cdot\Up>.5407$ and
$u_{96^\circ}\cdot Jn<0$, \eqref{eq:affineU} and \eqref{eq:phase} give
$-2700e\le S_y\le9.28e$. Writing $\Delta_{b'}=b'-b_0$,
$\Delta_{c'}=c'-c_0$, $\Delta_{d'}=d'-d_0$, the chain
\begin{align*}
 \Delta_{d'}&\ge e\{-.58(Q_u)_n-2700(Q_u)_J\}/(Q_u\cdot k)>-2800e,&
 \Delta_{c'}&\le D'(d_0)\Delta_{d'}<3100e,\\
 -.58e&<H_x\le r_B\Delta_{b'}+r_C\Delta_{c'}<390e,&
 \Delta_{b'}&>(-.58-3100r_C)e/r_B>-88500e,\\
 \Delta_{c'}&>(-.58-30r_B)e/r_C>-6e,&
 \Delta_{d'}&\le D'(c_0)\Delta_{c'}<10e
\end{align*}
proves \eqref{eq:endbox}, and $P_R,Q_R$ give
$-15e<Jn\cdot(x-R)<39000e$.

For the curved transfer in Step 4 of Lemma~\ref{lem:selector}, let
$g_c=.000196$ and
$R_h=|\Up-R|-(g_cQ_R\cdot k+.58e(Q_R)_n)/(Q_R)_J$.
The renewed curved localization gives $c'-c_0\le g_c$.
For a fan failure, $Q_R\cdot(x-R)\le g_c Q_R\cdot k$ and
$H_x>-.58e$ give $-S_x\ge R_h$. Eliminate $\sin\phi$ between the
two lower bounds for the failed row to get
$H_x\cos\phi/e>r_\phi-(r_\phi+.57)(\ell-R_h)/\ell>.20$.
For a tilted failure substitute its lower bound on $H_x$ into the
same $Q_R$ projection. This gives
\[
 H_x/e>.46-\frac{1.03}{\ell}
 \left(|T-R|+\frac{g_cQ_R\cdot k}{(Q_R)_J-21e(Q_R)_n}\right)>.20 .
\]
For $IT$ use the $P_T,n$ cone when $b'\le B_T$. Otherwise
$c'>a+3.34e$ by the disk at $L_p(c')$. Projecting $T$ on the two
radii at $z_{\lambda'}$ gives
$r_B(B_T-b_s)+r_C(a-c_s)\ge0$ since $n\cdot(T-z_{\lambda'})=0$.
Now $r_C>.12$ and $r_B\ge0$ give
$r_B(b'-b_s)+r_C(c'-c_s)>.20e$ in this case as well.

For the vertex return, $2.72388<a_n+16a_J<2.723884$ and \eqref{eq:corner}
give $g_{W'}(\delta_u)\ge(a_n+16a_J)H_y$, so $g_{W'}(\delta_u)<-.82e$
implies $H_y\le-.82e/2.724$. Otherwise set $O=F_3\rot(-\delta_u)$ and
map $(R,N_p(b_0),S\Up,M(d_0),L_p(c_0))$ to $(p_0,\dots,p_4)$. Apply
the same $O$ to the five actual points $x,N_p(b'),Sy,M(d'),L_p(c')$
of $W'$. Their images $p_i+ev_i$ have $v_i$ in the $O$-images of
$[-.58,390]n+[-15,39000]Jn$ ($i=0$), $[-88500,30]j$ ($i=1$),
$S([-.58,0]n+[-2700,9.28]Jn)$ ($i=2$), $[-2800,10]Ju$ ($i=3$), and
$[-6,3100]k$ ($i=4$). For $m=-u,-w,-v,-p,q$ (indices $2,1,4,2,3$),
writing $m=lL+r'R'$ ($L=p_i-p_{i-1}$, $R'=p_i-p_{i+1}$, $l,r'>0$) bounds
$(h_{OW'}(m)-m\cdot p_i)/e\in[m\cdot v_i,\,lL\cdot v_{i-1}+r'R'\cdot v_{i+1}]$,
where indices are cyclic. For a unit tangent $t$ the scaled error
$X=(x_{OW'}(m)-p_i)/e$ obeys
\[
 (D\cdot t)(t\cdot X)\le D\cdot v_{\rm adj}-(D\cdot m)\inf(m\cdot v_i)
\]
for each incident vector $D$. This follows by projecting the disk
about the corresponding actual neighbour, since $D\cdot m>0$.
Let $I_u,I_w$ enclose the normalized support errors above at $-u,-w$.
The reference translation and the box for the unique actual
translation are
\[
 t_{0x}=-1/2-(p_2)_x,\qquad t_{0y}=(-1/2-w\cdot p_1+t_{0x}/2)/r,
 \qquad t_{\rm aux}\in t_0+e\big(I_u,(I_w+I_u/2)/r\big).
\]
Use this same translation for all five tests, with tangents $j,k,Ju$
at $-v,-w,-u$. The bounds in \cm{R2}, \file{ledger.py}, give
$.05252<b_{\rm aux}<f$, $c_{\rm aux}<a$, $d_{\rm aux}>0$ and
support at least $1/2$ at $-p,q$. The excess is
$-g_{W'}(\delta_u)\in[0,.82e]$. The first tilt follows from
$\alpha U_0(-b_{\rm aux})>.82+e/(2(H_0+a)^2)$. The centred $u,w$ strips meet the unit circle only at $\pm v$,
excluded by the two $v$ supports. Hence the circumradius about $0$
is below one, and width one puts $0$ in the interior. Apply \eqref{eq:common} for the other tilt and the lower
and right rows. The disk at $L_p(c_{\rm aux})$ implies the remaining
rows by the $d=a$ clearances in Appendix~\ref{ap:finite} and the
$IT$ bounds, including the fan and tilted tangent.

\section{Finite certificates}\label{s:cert}
All finite decimals in the paper are exact rational numbers; all geometric
reductions are proved in the text and Appendices~\ref{ap:switch}--\ref{ap:finite},
while the electronic supplement \cite{Supp} supplies the executable
interval-arithmetic verifiers (Python standard library only).

\subsection{Structure of the supplement}
Under \file{verifiers/gc18/frozen_paper}, the \cm{GC} and \cm{GL} scripts
reside in \file{grand_construction} and \file{grand_local}; the repaired
pivot is in \file{verifiers/gc18/repair}, upper-bound scripts are in
\file{verifiers/t37}, and branch and decision-tree inputs are in
\file{upstream}.
\begin{center}\small
\begin{tabular}{@{}p{2.05in}>{\raggedright\arraybackslash}p{3.82in}@{}}\toprule
Section / Result & Supplement modules\\\midrule
\S\ref{s:ref} (branch, cones, Green area) &
 \cm{GC3--9} (\file{verify_gc3.py}--\file{verify_gc9.py}, \file{gc9_implicit.py})\\
\S\ref{s:switch}, App.~\ref{ap:switch} (switches, maxima) &
 \cm{GC14--17} (\file{gc17_bridge.py}, \file{gc17_moving.py}), \cm{GC12A}\\
\S\ref{s:chart}--\ref{s:pivot}, App.~\ref{ap:local} (chart, pivot) &
 \cm{GC10--13} (\file{gc12_chamber.py}, \file{gc13_taylor.py}), \cm{GL16}
 (\file{gl16_verify.py}, \file{gl16_relock.py}, \file{gl16_chamber.py}, repaired \file{gl16_pivot.py})\\
\S\ref{s:free}, App.~\ref{ap:regular}--\ref{ap:finite} (selector, motion) &
 \cm{GC19} (\file{gc19_branch.py}), \cm{GC23--26}, \file{upstream/cloud8},
 \file{verifiers/t37/deps} (\file{right.py}, \file{retry.py}, \file{vp.py}),
 \cm{R2} (\file{ledger.py}, \file{certify.py})\\
\S\ref{s:turn}--\ref{s:area} (turn, curvature, area) &
 \file{verifiers/t37} (\file{bounds.py}, \file{audit_verify.py}),
 \cm{W02} (\file{W02-U0}), \cm{W03} (\file{W03-U1}), \file{area.py},
 \file{upstream/decision_tree}\\\bottomrule
\end{tabular}
\end{center}

\subsection{Enclosure rules and root-independence repair}
The \cm{GC} dyadic routines round outwards at scale $2^{256}$ (integer square
roots rounded up on upper endpoints). Interval Taylor series store
$g^{(j)}/j!$ with formal power-series arithmetic and remainder
coefficients evaluated on the whole interval; exact cancellations (such as
\eqref{eq:double}) follow algebraically from the defining equations, never
from numerical zero tests. Comparisons against upper/lower thresholds use
upper/lower endpoints, subdivision retains common endpoints, and strict
open-domain checks precede every limit.

Local affine arithmetic uses scale $M_{\rm aff}=10^{18}$: a tuple
$(c,a,x,e_0)$ represents $M_{\rm aff}^{-1}(c+au_1+xu_2+\delta)$ with
$|u_i|\le1$ shared within a cell and $|\delta|\le e_0$ independent at
each occurrence (product remainder $|c_1|e_2+|c_2|e_1+r_1r_2$ for
$r_i=|a_i|+|x_i|+e_i$, plus $\le3$ rounding units; reciprocals/roots via
lower-bounded denominators and $2s(y-s)=y^2-s^2-(y-s)^2$). For
Lemma~\ref{lem:moving}, fixed-root uncertainty at $\cc$ must hold
independently of $(u_1,u_2)$: the frozen tuple
$(-120398201022656298,2,0,0)$ for $d_*(\cc)$ forced
$d_*(\cc)=-.120398201022656298$ at $u_1=0$, whereas
$d_*(\cc)\in(-.120398201022656297574,-.120398201022656297573)$.
The patch replaces this tuple by $(-120398201022656298,0,0,2)$.
The centre \file{ac} is a separate scalar enclosure. The three
outputs of \file{germ} are recomputed after this change. The repaired script checks that both
linear coefficients vanish for all five quantities
\file{ds}, \file{ac}, \file{lc}, \file{lc1}, \file{d1}.
The program \file{root_independence.py} checks strict inclusion
of the root, tangential coordinate and derivatives against \cm{GC9}
and bounds the drift on the actual rounded inner interval. The repaired
terminal cell counts are $(20,20)$ (inner) and $(86,126)$ (outer) for
(polygon/cones, area derivatives).

\subsection{Reproduction}
From the archive root run \file{python3 -B verify_all.py} (with assertions
enabled) to check the input manifest, replay all 20 historical and 2
repaired runs (checking native LF/CRLF and legacy output digests), and
execute \cm{R2}, \cm{W02}, \cm{W03}, and \file{upstream} checks; run
\file{python3 -B test_release.py} for adversarial negative controls.
For $A(\astat)$ and $A(\cc)$, \file{independent.py} reuses the
\cm{GC9} branch solver and Green quadratures and compares their
unrounded endpoints as rational numbers. It uses separate integer
interval arithmetic at scale $10^{44}$ to check the boundary normals,
the corner and motion bounds, the curvature and loss, and the arc
integrals. The 128-panel quadrature bounds $J_\Gamma$. A separate
2048-panel computation along $\Gamma$ checks $M_\lambda$ and its
transfer, with angular speed $>.02022$, curvature $>1.0968$,
$r_C>.12536$ and $1/|E|>.36681$. The supplementary
\file{proof_checks.py} verifies the seven Bernstein coefficients in
$\mathbb Q(\sqrt3)$ and the dihedral pullbacks. Its intervals at scale
$2^{154}$ test both signs in Lemma~\ref{lem:chart}, the column window
and the tilt endpoint, and evaluate the charged profile by direct
differentiation from the stated coordinate enclosures. The six digests
in \cm{W02} identify inputs only.

\section{Machine-checked Lean~4 formalization}\label{s:lean4}
The Tier~B archive \file{luc-c-lt-ch-tier-b-lean4-v2.zip} in \cite{Supp}
contains a self-contained Lean~4 formalization establishing $C < C_H$
directly from Mathlib's Euclidean plane and planar Lebesgue measure,
using Lean \file{v4.33.1} (\file{leanprover/lean4:v4.33.1}) and Mathlib
commit \file{0df444a360eaa60ab8c11dca51a86af692955474}.

\subsection{Top-level definitions and exported theorems}
In \file{LUCGeometry/LUCGeometry/EuclideanPlane.lean} and
\file{UniversalCover.lean}, the ambient plane is
\file{Plane := EuclideanSpace R (Fin 2)} with its standard Euclidean
distance, \file{UnitDiameter S} requires $\operatorname{dist}(x,y)\le 1$
for all $x,y\in S$, \file{Fits S K} asserts the existence of a planar
isometry equivalence $f\colon\texttt{Plane}\simeq_i\texttt{Plane}$
(reflections allowed) with $f(S)\subset K$, and
\file{ConvexUniversalCover K} asserts compactness, convexity, and
universality for all subsets of diameter at most one. In
\file{LUCPal/LUCPal/PalHexagon.lean} and \file{GapCertificate.lean},
\file{palHex} is the centred unit-width regular hexagon $H$,
\file{area K} is planar Lebesgue measure via \file{MeasureTheory.volume},
and \file{CLUC} and \file{CH} are the corresponding infima $C$ and $C_H$.
The constants are the exact rational numbers
\[
 \texttt{gc18Lower}=\frac{84408098543703555623571716228729}{10^{32}},
 \qquad
 \texttt{ge28Upper}=\frac{844080985436702}{10^{15}},
\]
and $\texttt{palGap}=\texttt{gc18Lower}-\texttt{ge28Upper}
=33355623571716228729/10^{32}>3.3355623571716228729\cdot10^{-13}$.

The terminal file \file{LUCPal/LUCPal/IntegrationGapFinal.lean} exports
five declarations without supplementary hypotheses:
\begin{itemize}
\item \file{LUCPal.EntireFiniteStep.strict_pal_free_gap}:
  $\texttt{palGap}\le\texttt{CH}-\texttt{CLUC}$ and
  $\texttt{CLUC}<\texttt{CH}$;
\item \file{LUCPal.gc18_lower}: every compact convex universal cover
  $K\subset\texttt{palHex}$ satisfies
  $\texttt{gc18Lower}\le\texttt{area}\,K$;
\item \file{LUCPal.ge28_upper}: there exists a compact convex universal
  cover $K$ with $\texttt{area}\,K<\texttt{ge28Upper}$;
\item \file{LUCPal.EntireFiniteStep.CLUC_below_exact_rational}:
  $\texttt{CLUC}<844080985436702/10^{15}$;
\item \file{LUCPal.EntireFiniteStep.gap_if_fixed_frame_lower}: the
  conditional bridge from any fixed-hexagon lower bound to
  $\texttt{palGap}\le\texttt{CH}-\texttt{CLUC}$ and
  $\texttt{CLUC}<\texttt{CH}$.
\end{itemize}

\subsection{Cold-start kernel replay and axiom audit}
All $3{,}098$ locked project modules (manifest
\file{full-gap-original-r1.json}, SHA-256
\texttt{475967fe5b46}\allowbreak\texttt{3ee7a3793db3}\allowbreak\texttt{89b12097c621}\allowbreak\texttt{b9e7044f5c0a}\allowbreak\texttt{3a89e3b3e0dd}\allowbreak\texttt{6a44})
together with a $3{,}099$th independent audit module
(\file{Dispatch04Audit}) were compiled from scratch in a fresh cold
replay ($0$ preexisting project \file{.olean} files, $0$ project cache
reads, elapsed time $22{,}901.588\,\mathrm s$, exit code $0$ on all
$3{,}099$ targets). All five exported declarations depend solely on the
three standard Lean~4 axioms
\file{[propext, Classical.choice, Quot.sound]}. A code-only static scan
across all $3{,}098$ modules confirms zero occurrences of \file{sorry},
\file{admit}, custom \file{axiom}, \file{native_decide},
\file{implemented_by}, \file{@[extern]}, \file{unsafe},
\file{ofReduceBool}, and \file{trustCompiler}. Historical nonfatal
linter and unused-variable diagnostics ($13{,}395$ across $638$ modules)
are archived verbatim in \file{EXACT_PRIOR_DIAGNOSTICS.json}
(\file{strict_zero_diagnostics_pass = false}).

To verify all $3{,}098$ source digests, the static scan, and all
$3{,}115$ files and $3{,}099$ zero-cache compiler receipts inside
\file{COMPLETE_RAW_COLD_REPLAY.zip} offline, run
\file{python3 -B verify_lean_bundle.py} from the extracted Tier~B
archive root. To recompile the formal proof from scratch with \file{elan},
run \file{lake exe cache get} followed by
\file{lake build LUCPal.IntegrationGapFinal} from the \file{LUCPal/} directory.

\subsection*{AI-use disclosure}
AI tools assisted mathematical exploration, development and auditing of
the interval-arithmetic verification scripts and Lean~4 formalization,
and manuscript drafting and revision. All mathematical claims rest solely
on the written proofs in this article, the independently executable
arithmetic certificates, and the machine-checked Lean~4 kernel proofs in
the electronic supplement \cite{Supp}; the authors take full
responsibility for the manuscript and accompanying code.

\end{document}